\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Calibrated radar reflectors and sharp finite-aperture recovery of homogeneous conformal clocks},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\distz}[1]{\left\|#1\right\|_{\Z}}
\newcommand{\norm}[2]{\left\|#1\right\|_{#2}}
\newcommand{\risk}{\mathcal R}
\title{Calibrated Radar Reflectors and Sharp Finite-Aperture Recovery of Homogeneous Conformal Clocks}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{QCSR-M, Revision 6 \quad 29 December 2026 (citation refresh)}
\begin{document}
\maketitle
\begin{abstract}
How do calibrated reflector placement, feedback and timestamp precision affect recovery of a time-dependent homogeneous metric? In a spatially flat homogeneous line we first fix known comoving reflector radii and a normalized conformal clock $F$ with positive bounded derivative and bounded second derivative. For complete proper-time return functions on a fixed finite aperture with deterministic timing error $\delta$, a dually badly approximable vector of $m$ shift ratios gives sharp uniform derivative and metric minimax modulus $\Theta(\delta^{m/(2m+1)})$ for each fixed $m\ge1$. Bounded-radius algebraic designs, bounded legal signed words and calibrated lower clock pairs include both one-sided derivative priors. We then fix the golden pair, strict calibrated prior and its narrower sufficient aperture, and count at most $n$ physical forward echoes. For predetermined exact menus the risk lies between $a_\epsilon n^{-2/3-\epsilon}$ and $A n^{-2/3}$ for every fixed $\epsilon>0$: power $2/3$ is sharp, not the multiplicative rate. Deterministic exact feedback attains $\Theta(n^{-1})$. With arbitrary bounded additive return errors, deterministic feedback has the sharp joint minimax order $\Theta(\max\{n^{-1},\delta^{1/3}\})$, uniformly for large $n$ and small $\delta$. A shared noisy Q-channel grid and one charged forward residual per nominal inverse step, robust even to wrong measured cells, give stable bounded-strip transport and physical secants; exact transcript perturbations and complete-map midpoint aliases prove both lower bounds. Thus feedback reaches the complete-function noise floor at order $\delta^{-1/3}$ individual returns, with crossover $\delta$ of order $n^{-3}$. The fixed-menu noisy multiplicative rate remains open. Adaptive access requires reproducible exact controlled emissions, not a single irreversible chronological experiment. Finally, with two unknown stationary comoving reflectors from a compact uniformly badly approximable ratio prior and strict calibration, complete labeled echoes on a sufficient fixed aperture identify the local metric and both radii. Joint and derivative risk remain $\Theta(\delta^{1/3})$ for every nonempty stated geometry prior. Each absolute radius has the same sharp rate under a feasible common-scale segment; the relative ratio has a uniform $O(\delta)$ modulus, sharply linear in the interval geometry model precisely under the all-scale ratio-gap condition. Calibrated two-chord subtraction cancels the unknown shift drift; a physical scale-changing clock gives the matching absolute lower. With the same unknown geometry and aperture, deterministic exact adaptive individual-return recovery attains sharp joint and derivative order $\Theta(n^{-1})$ by discovering one physical reference orbit and calibrating its signed short prefixes. Each radius has simultaneous $O(n^{-1})$ upper risk, without a universal radius-only lower. With unknown geometry the same deterministic count--precision law $\Theta(\max\{n^{-1},\delta^{1/3}\})$ holds: a wrong-cell-safe shared residual preserves the reference word and signed short prefixes, with both absolute radii estimated jointly. Fixed-geometry midpoint transcripts and protected-endpoint aliases give matching lower bounds. No randomized lower, statistical or curvature result is asserted.
\end{abstract}

\section{Question and context}
A received echo is a proper-clock timestamp, not a directly measured conformal coordinate. In a homogeneous comoving model with calibrated radii, a complete echo function is a nonlinear conjugation of a translation. Periodic clock perturbations can be invisible to one translation, while near-common periods can make the timing discrepancy small across several translations. We ask how many calibrated radii and which fixed designs improve sharp worst-case local stability when the emission aperture does not increase. A second question fixes the golden pair and the aperture and instead counts individual forward return timestamps: can deterministic feedback in the next physical emission improve the optimal recovery exponent compared with every predetermined menu? A third, joint resource question asks whether the exact feedback advantage survives bounded adversarial timestamp errors on every charged observation, and what count and precision must be supplied together. A fourth question removes known reflector radii from the complete-function experiment, while retaining proper-time and metric calibration, and asks whether the absolute and relative geometry can be recovered together with the local clock. A fifth question counts individual exact adaptive returns in the same unknown-geometry experiment. A sixth asks whether the same sharp joint count--precision law holds for those unknown reflectors under adversarial return-time errors.

Radar methods use emission and reception clocks in a specified relativistic geometry \cite{perlick,dolby}; general Lorentzian inverse problems using light observation sets have different data and gauge freedoms \cite{kurylev}. Our exact two-world comparison reduces to a finite-interval system of boxcar integrals. The local two-radii theorem \cite{berensteinGay,volchkov} already gives exact uniqueness for two incommensurate lengths on a sufficiently large interval. Multichannel convolution and strongly coprime deconvolvers are well established \cite{casey,berensteinYger}; badly approximable boxcar lengths are central to periodic statistical reconstruction \cite{johnstone,deCanditiis,penskySapatinas}. In particular, the improvement of conditioning with additional channels is known. Classical simultaneous and dual transference is reviewed in \cite{german}. Section~\ref{sec:context} specifies the overlap and the difference in the physical data and loss.

Our first contribution is the sharp nonlinear proper-timing sup-norm estimate on a fixed proper-time interval, with matching lower clocks respecting calibration even at either endpoint of the derivative prior. Section~\ref{sec:adaptive-echo} gives the second contribution: for the strict calibrated golden pair, predetermined finite menus have sharp power $2/3$ (with possible subpower gap), whereas deterministic exact feedback has sharp multiplicative order $n^{-1}$. The separation uses smooth all-menu exact aliases and a charged forward-only adaptive algorithm with a single reused grid, not access to an inverse-time oracle. Section~\ref{sec:noisy-feedback} establishes the third contribution for that same strict golden experiment: deterministic hard-budget adaptive risk is $\Theta(\max\{n^{-1},\delta^{1/3}\})$ even for history-dependent bounded errors. A wrong-cell-safe residual correction and legal physical transport yield a joint upper bound, and distinct transcript and complete-map aliases give the two uniform lower bounds. The inherited noisy fixed-menu bounds remain nonmatching in their count exponent. All query results concern reproducible controlled access to the same fixed clock, not a single irreversible chronology. Section~\ref{sec:unknown-reflectors} answers the fourth question on a sufficient common finite aperture: subtracting two legal chords based at the target and at calibrated zero yields sharp joint cubic-root noise stability despite unknown shifts, and normalized long-word drift yields linear relative-ratio stability with explicit prior-dependent sharpness. A scale-changing physical lower pair preserves the strict calibration; fixed geometries give the joint metric lower even without scale slack. Section~\ref{sec:adaptive-unknown-reflectors} answers the fifth question: shared physical orbit discovery, signed adjacent-prefix calibration and transported charts yield sharp exact hard-count derivative and joint order $n^{-1}$ uniformly over the stated compact geometry prior. The fixed-geometry transcript lower does not imply separate radius lower bounds. Section~\ref{sec:noisy-unknown-reflectors} answers the sixth question: the noisy shared residual, sign-preserving additive conformal drift and calibrated short prefixes give sharp joint and derivative order $\Theta(\max\{n^{-1},\delta^{1/3}\})$ for unknown geometry, with actual midpoint aliases at every small noise tolerance. These questions are separate from the matched-one-echo and scalar-readout programme of QCSR-U Revision 15 \cite{qcsru}; none reconstructs general spacetime geometry or curvature or proposes an apparatus implementation.

\section{Physical experiment and decision problem}\label{sec:model}
On a spatially flat homogeneous comoving line, write
\begin{equation}
 ds^2=-dt^2+a(t)^2dx^2,\qquad
 F(t)=\int_0^t\frac{d\tau}{a(\tau)},\qquad a=1/F'.
 \label{eq:metric}
\end{equation}
The source is at $x=0$ and the reflectors at known positive coordinate radii $L_j$, fixed in the common spatial calibration. The time $t$ is source proper time. Each labeled channel uses a stipulated immediate passive reflection; the spatial domain includes the complete null paths, without obstruction by other reflectors, unknown delays or mirror motion. Only the return clock is observed. Reflection clocks and conformal coordinates are not extra measurements.

Fix $0<c\le C<\infty$, finite $K\geq0$, and a connected time interval $D$ containing 0. The admissible clocks are
\begin{equation}
 \mathcal F=\{F\in C^2(D): F(0)=0,\ F'(0)=1,\ 
 c\leq F'\leq C,\ |F''|\leq K\}.
 \label{eq:prior}
\end{equation}
Regularity up to the used endpoints is understood; one may take $D=\R$. The normalization fixes the conformal origin and spatial scale convention; the reflectors do not calibrate themselves. For null rays $dx/dt=\pm F'(t)$, integration on the outward and inward legs yields, with $S_j=2L_j$,
\begin{align}
 H_j[F](t)&=F^{-1}(F(t)+S_j/2),\\
 R_j[F](t)&=F^{-1}(F(t)+S_j),\\
 S_j/C&\leq R_j[F](t)-t\leq S_j/c .
 \label{eq:echo}
\end{align}
Both inverses are unique, and $t<H_j[F](t)<R_j[F](t)$. The conformal advance $S_j$ is a calibrated model parameter, not the measured proper-time duration.

Let $J=[u,v]$, $\ell=v-u>0$, be the target interval, $E=[e_-,e_+]$ a common finite emission aperture, and $S_*=\max_jS_j$. Require $D$ to contain $0,E$ and every $[t,t+S_*/c]$ for $t\in E$. Then $F(t+S_j/c)\geq F(t)+S_j$, so all half and full trips exist on $D$. This larger return-clock domain is not an extra observed emission aperture.

For a tuple of bounded functions on $E$ let $\norm{Y}{E}=\max_j\sup_{t\in E}|Y_j(t)|$. Data are arbitrary real bounded functions with $\norm{Y-R[F]}{E}\leq\delta$. We define the deterministic minimax derivative risk
\begin{equation}
 \risk_m(\delta)=\inf_{\widehat f}\ 
 \sup_{F\in\mathcal F}\ 
 \sup_{\norm{Y-R[F]}{E}\leq\delta}
 \norm{\widehat f(Y)-F'}{J},
 \label{eq:risk}
\end{equation}
where $\norm{f}{J}=\sup_J|f|$ and the subscript $m$ denotes $m+1$ channels. The estimator knows the prior and calibration, not the unknown clock. No probabilistic noise model, differentiation of measured maps or finite-reading inference is implicit in \eqref{eq:risk}; the distinct deterministic hard-budget query experiments are defined explicitly in Sections~\ref{sec:adaptive-echo}, \ref{sec:noisy-feedback}, \ref{sec:adaptive-unknown-reflectors} and~\ref{sec:noisy-unknown-reflectors}.

If $1\notin[c,C]$ the class is empty; no nonempty-class risk is asserted. If the prior is consistent and $K=0$, connectedness forces $F'=1$, hence $F=t$; the same holds for $c=C=1$. These singleton cases have identically zero risk. Otherwise the nondegenerate case is
\begin{equation}
 K>0,\quad c<C,\quad c\leq1\leq C .
 \label{eq:nondeg}
\end{equation}
The witnesses below show nondegeneracy even when $1$ is an endpoint.

\section{Main results}
\begin{theorem}[Sharp fixed-design modulus]\label{thm:main}
Let $m\geq1$ be fixed, $S_0=P>0$, $S_j=P\alpha_j$ for $1\leq j\leq m$, and let the positive ratio vector $\alpha$ satisfy
\begin{equation}
 \distz{n\cdot\alpha}\geq \kappa\|n\|_\infty^{-m}
 \quad(n\in\Z^m\setminus\{0\}),\qquad 0<\kappa\leq1,
 \label{eq:dual}
\end{equation}
where $\distz{x}$ is nearest-integer distance. Fix $r_0>0$ and assume
\begin{equation}
 E\supset [u-S_*/c-r_0,\ v+S_*/c+r_0].
 \label{eq:aperture}
\end{equation}
Take $D$ as specified in Section~\ref{sec:model}; e.g.,
$D=[\min(0,e_-)-r_0,\max(0,e_++S_*/c)+r_0]$.
Under \eqref{eq:nondeg}, with $r_m=m/(2m+1)$ there exist positive fixed $B_-,B_+,\delta_0$ such that
\begin{equation}
 B_-\delta^{r_m}\leq\risk_m(\delta)\leq B_+\delta^{r_m}
 \quad(0<\delta\leq\delta_0).
 \label{eq:main}
\end{equation}
The upper bound holds for all $\delta\geq0$, and exact maps determine $F'$ on $J$ at zero noise. The same sharp order holds for uniform losses in $a$ and $a^2$. Constants can depend on the fixed geometry, dimension, prior and target interval; no uniform-in-$m$ assertion is made.
\end{theorem}

\begin{theorem}[Golden pair, asymmetric sufficient aperture]\label{thm:gold}
Let $m=1$, $Q=\varphi P$, $\varphi=(1+\sqrt5)/2$, and shifts $P,Q$. The entire conclusion of Theorem~\ref{thm:main} holds with exponent $1/3$ under the possibly smaller aperture
\begin{equation}
 E\supset [u-Q/c-r_0,\ v+P/c+r_0],
 \label{eq:goldap}
\end{equation}
with the same return-domain requirement (now $S_*=Q$).
\end{theorem}

\begin{theorem}[Bounded-radius designs and reflector count]\label{thm:count}
For any fixed $m\geq1$ set
\begin{equation}
 \theta_m=\begin{cases}\varphi,&m=1,\\2^{1/(m+1)},&m\geq2,\end{cases}
 \qquad \alpha_j=\theta_m^j\quad(1\leq j\leq m).
 \label{eq:design}
\end{equation}
Then \eqref{eq:dual} holds with $\kappa=(2\sum_j\alpha_j+1)^{-m}$. All shifts are in $[P,2P)$ and rationally independent. A common aperture containing $[u-2P/c-r_0,v+2P/c+r_0]$, and a common domain containing the $2P/c$ return extension, suffice for every fixed design. With the other parameters fixed and a nondegenerate prior,
\begin{equation}
 \frac{\risk_{m+1}(\delta)}{\risk_m(\delta)}
 =O\!\left(\delta^{1/[(2m+1)(2m+3)]}\right)
 \longrightarrow0\quad(\delta\downarrow0),
 \label{eq:ratio}
\end{equation}
where each risk refers to its specified design.
\end{theorem}
These are distinct fixed designs, not necessarily nested. The claim is not an optimization over arbitrary geometries or that every additional reflector improves the exponent. For the strict calibrated golden pair, the separate individual-query Theorems~\ref{thm:echo-fixed} and~\ref{thm:echo-ad} establish respectively sharp predetermined power $2/3$ and sharp deterministic adaptive order $n^{-1}$; full definitions and proofs appear in Section~\ref{sec:adaptive-echo}. For that same strict golden experiment Theorem~\ref{thm:noisy-feedback} proves the sharp joint deterministic adaptive law \eqref{eq:noisy-main} with arbitrary bounded return-time error on every observation, including the preparatory table. The fixed-menu noisy bounds \eqref{eq:echo-fixed-noise} do not give a sharp joint multiplicative rate. Theorem~\ref{thm:adaptive-unknown-reflectors} instead counts exact adaptive returns with unknown geometry and the common enlarged aperture; it establishes joint and derivative order $n^{-1}$. Theorem~\ref{thm:noisy-unknown-reflectors} extends this unknown-geometry experiment to the sharp deterministic joint count--precision law \eqref{eq:nu-main}.

\section{Arithmetic of the calibrated ratios}\label{sec:arithmetic}
These classical elementary arguments are included to specify constants and give approximants at every scale without assuming gaps between multidimensional best denominators. Put $A=\sum_j\alpha_j$ and $L=A+m+1$.

\begin{lemma}[Algebraic dual bound]\label{lem:norm}
The vector \eqref{eq:design} obeys \eqref{eq:dual} with $\kappa=(2A+1)^{-m}$.
\end{lemma}
\begin{proof}
For $m\geq2$, $X^{m+1}-2$ is Eisenstein at 2; for $m=1$ the minimal polynomial is $X^2-X-1$. Thus $\theta_m$ is an algebraic integer of degree $m+1$, and its powers through degree $m$ are rationally independent. Every conjugate $\theta'$ has $|\theta'|\leq\theta_m$: they are rotations of the positive root in the first case and $-1/\varphi$ in the second. For $n\ne0$ put $H=\|n\|_\infty$ and choose integer $n_0$ so that $|n_0+n\cdot\alpha|=\distz{n\cdot\alpha}$. Then $|n_0|\leq AH+1/2$. The polynomial value $B(\theta_m)=n_0+\sum_j n_j\theta_m^j$ is a nonzero algebraic integer by minimal degree. The field norm is a nonzero integer (equivalently the multiplication determinant in the integral power basis). For each of its $m$ other conjugates,
\[
 |B(\theta')|\leq AH+\tfrac12+H\sum_j|\theta'|^j\leq(2A+1)H.
\]
Hence $1\leq|\mathrm{Norm}(B)|\leq |B(\theta_m)|[(2A+1)H]^m$. This gives the required constant. The nearest-integer choice minimizes the absolute form, so the same lower bound holds for every $n_0$.
\end{proof}

\begin{lemma}[Explicit dual-to-simultaneous transference]\label{lem:trans}
Under \eqref{eq:dual}, for every integer $q\geq1$,
\begin{equation}
 \eta(q):=\max_j\distz{q\alpha_j}\geq\lambda q^{-1/m},\qquad
 \lambda=\kappa/m .
 \label{eq:sim}
\end{equation}
\end{lemma}
\begin{proof}
Choose each $p_j$ nearest $q\alpha_j$, and $H_0=\lfloor q^{1/m}\rfloor$. The $(H_0+1)^m>q$ integer vectors in $\{0,\ldots,H_0\}^m$ have only $q$ residues of their dot products with $p$ modulo $q$. A collision produces nonzero $n$ with $H=\|n\|_\infty\leq H_0$ and $n\cdot p/q$ integral. Then
\[
 \kappa H^{-m}\leq\distz{n\cdot\alpha}
 \leq |n\cdot(\alpha-p/q)|\leq mH\eta(q)/q.
\]
Rearrange to $\eta(q)\geq\kappa q/(mH^{m+1})\geq\lambda q^{-1/m}$. The strict cardinality inequality includes perfect powers and $q=1$. No reverse transference is needed.
\end{proof}

\begin{lemma}[Dual near returns at every scale]\label{lem:dual}
For each integer $N\geq1$ there exist integers $n_0,n_1,\ldots,n_m$, $n\ne0$, with
\begin{align}
 \kappa N^{-m}&\leq |n_0+n\cdot\alpha|\leq N^{-m},\\
 |n_0|+\sum_j|n_j|&\leq LN.
 \label{eq:near}
\end{align}
In particular $h=P(n_0+n\cdot\alpha)$ satisfies
\begin{equation}
 P\kappa N^{-m}\leq |h|\leq PN^{-m}.
 \label{eq:h}
\end{equation}
\end{lemma}
\begin{proof}
Partition $[0,1)$ into $N^m$ half-open bins; the $(N+1)^m$ fractional parts of $k\cdot\alpha$, $k\in\{0,\ldots,N\}^m$, give two in the same bin. Their difference has form $n_0+n\cdot\alpha$ with nonzero $n$, $\|n\|_\infty\leq N$, and magnitude at most $N^{-m}$. The lower magnitude bound is \eqref{eq:dual}, and $|n_0|\leq AN+1$, giving the length bound. The counting candidates need not be comparable to the word length; no computational complexity claim is made.
\end{proof}

\begin{lemma}[Simultaneous near returns at every scale]\label{lem:sim}
For every integer $N\geq1$ there is an integer $q$ with
\begin{equation}
 \lambda^m N^m\leq q\leq N^m,\qquad
 \lambda/N\leq\eta(q)\leq1/N.
 \label{eq:qcomp}
\end{equation}
\end{lemma}
\begin{proof}
The $N^m+1$ points of coordinatewise fractional parts of $k\alpha$, $0\leq k\leq N^m$, occupy $N^m$ boxes of side $1/N$ in the unit cube. A collision gives $1\leq q\leq N^m$, $\eta(q)\leq1/N$. By \eqref{eq:sim}, $q\geq\lambda^mN^m$; by $q\leq N^m$, $\eta(q)\geq\lambda/N$.
\end{proof}
The two constructions are independent: the simultaneous approximant need not correspond to the dual near-return word. Validity at every integer scale is essential to a minimax theorem at every sufficiently small noise radius.

\section{Nonlinear comparison and the finite legal word}\label{sec:upper}
Take admissible $F_A,F_B$, put $\epsilon=\norm{R[F_A]-R[F_B]}{E}$, $z=F_A(t)$, $X=F_A(E)$, and
\[
 g(z)=F_B(F_A^{-1}(z))-z,\qquad z\in F_A(D).
\]
At a common proper emission $t\in E$ the exact forward model implies
\begin{align}
 g(z+S_j)-g(z)
 &= F_B(R_j[F_A](t))-F_B(t)-S_j\\
 &= F_B(R_j[F_A](t))-F_B(R_j[F_B](t)).
 \label{eq:compare}
\end{align}
The two returned clocks and connecting segment belong to $D$, so
\begin{equation}
 |g(z+S_j)-g(z)|\leq C\epsilon\quad(z\in X).
 \label{eq:approx}
\end{equation}
This is a comparison of actual inverse maps in proper-time units, not a linearization or a direct observation of conformal travel residuals. At $z=F_A(t)$ the chain rule gives
\begin{align}
 g'(z)&=F_B'(t)/F_A'(t)-1,\\
 g''(z)&=F_B''(t)/F_A'(t)^2-F_B'(t)F_A''(t)/F_A'(t)^3,\\
 |g''|&\leq M:=K/c^2+CK/c^3 .
 \label{eq:gder}
\end{align}
Thus $|F_B'-F_A'|\leq C|g'|$. No derivatives of noisy data are used.

\subsection{Fixed strip with legal forward emissions}
For $t\in J$, \eqref{eq:aperture} and $F_A'\geq c$ imply $[z-S_*,z+S_*]\subset X$ with spare margins $cr_0$. Form the signed multiset of shifts from Lemma~\ref{lem:dual}, total at most $LN$ steps and final sum $h$. While both signs remain, add a positive one if the partial sum $w\leq0$, and a negative one if $w>0$. Each step has magnitude at most $S_*$, so the next sum remains in $[-S_*,S_*]$. Once one sign is exhausted, the remaining sums move monotonically from the current value to $h$, which is in this strip by \eqref{eq:h}. This covers either exhaustion order and empty lists. Hence the entire word stays bounded independently of $N$.

At a positive edge $y\to y+S_j$ of the translated strip, use the forward observation at emission $F_A^{-1}(y)\in E$. At a negative edge $y\to y-S_j$, use the forward observation at emission $F_A^{-1}(y-S_j)\in E$; its actual A-world return is $F_A^{-1}(y)$, and the comparison difference is taken with the opposite sign. Both endpoints lie in $X$. The B-world return at the same lower emission is in $D$, though not necessarily in $E$. This is a comparison device, not backwards signaling, noisy inverse-map iteration, or empirical serial propagation of timestamps.

Telescoping and Taylor's formula on the short chord inside $X$, for either sign of $h$, give
\begin{align}
 |g(z+h)-g(z)|&\leq LNC\epsilon,\\
 |g'(z)|&\leq\frac{LC\epsilon N}{|h|}+\frac{M|h|}{2}\nonumber\\
 &\leq\frac{LC}{P\kappa}\epsilon N^{m+1}+\frac{MP}{2}N^{-m}.
 \label{eq:tay}
\end{align}
The remainder bound is $M h^2/2$; the legal emission aperture does not grow with the word length.

\subsection{All-noise upper estimate and exact rigidity}
For $0<\epsilon\leq P$ take $x=(P/\epsilon)^{1/(2m+1)}$, $N=\lceil x\rceil$, $x\leq N\leq2x$. Multiply \eqref{eq:tay} by $C$ to obtain
\begin{equation}
 \norm{F_B'-F_A'}{J}\leq U(\epsilon/P)^{r_m},\qquad
 U=C\left(\frac{2^{m+1}LC}{\kappa}+\frac{MP}{2}\right).
 \label{eq:upper}
\end{equation}
The inner $C$ converts timing to comparison differences, the outer one comparison derivative to physical derivative. For $\epsilon>P$ the trivial bound $C-c\leq U$ (indeed $C\geq1$) extends the inequality; at $\epsilon=0$ let $N\to\infty$ in \eqref{eq:tay}. Thus exact maps determine the local derivative. If $0\in J$, normalization also fixes $F$ on $J$; otherwise only the metric there, not an additive value of $F$ or unobserved global extensions, is asserted.

Choose by a fixed selection rule any admissible clock whose exact returns fit the data within $\delta$, outputting its derivative on $J$. Feasible data always have a fit (the true clock); infeasible data may receive any output. Two fits are at echo distance at most $2\delta$, giving
\begin{equation}
 \risk_m(\delta)\leq B_+\delta^{r_m},\qquad
 B_+=U(2/P)^{r_m}.
 \label{eq:Bplus}
\end{equation}
This establishes the upper bound at every $\delta\geq0$ without an algorithmic efficiency or stochastic measurability claim; the unknown A used in the proof is not input to the estimator.

\section{Matching calibrated lower clock pairs}\label{sec:lower}
All clocks constructed below are smooth on the whole line and strictly increasing once the explicit thresholds hold. They restrict to the same fixed $D$ and all half- and full-trip inverse times are legal. The bounds use true inverse maps, not linearized residuals.

\subsection{Strict derivative prior \texorpdfstring{$c<1<C$}{c < 1 < C}}
Choose fixed $0<b\leq KP^2/(4\pi^2)$. For integer $q\geq1$, let $w=2\pi q/P$ and set
\begin{align}
 F_0(t)&=t,& F_q(t)&=t+\frac{b}{q^2}(1-\cos wt),\\
 F_q'(t)&=1+\frac{2\pi b}{Pq}\sin wt,&
 F_q''(t)&=\frac{4\pi^2 b}{P^2}\cos wt.
\end{align}
Both clocks satisfy the origin normalization. For
\begin{equation}
 q\geq q_{\rm str}:=\max\left(1,\frac{2\pi b}{P\min(1-c,C-1)},\frac{P}{\ell}\right)
 \label{eq:qstr}
\end{equation}
all bounds hold and a full sine period fits in $J$. The first return is exactly $t+P$ in both worlds. For $j\geq1$ put $T_j=t+S_j$; it is in $[t,t+S_j/c]$. The phase advance $2\pi q\alpha_j$ differs from an integer multiple of $2\pi$ by at most $2\pi\eta(q)$. Since cosine is 1-Lipschitz,
\[
 |F_q(T_j)-F_q(t)-S_j|\leq2\pi b\eta(q)/q^2 .
\]
The genuine inverse satisfies $F_q(R_j[F_q](t))=F_q(t)+S_j$. Using $F_q'\geq c$ on the segment between reference and actual return,
\begin{equation}
 |R_j[F_q](t)-R_j[F_0](t)|\leq\frac{2\pi b}{c}\frac{\eta(q)}{q^2}.
 \label{eq:strictinv}
\end{equation}
This is uniform over all emissions, including the ends of $E$. Meanwhile $\norm{F_q'-F_0'}{J}=2\pi b/(Pq)$, independently of the location of $J$. Taking a denominator from \eqref{eq:qcomp} above the threshold yields
\begin{align}
 \norm{R[F_q]-R[F_0]}{E}&\leq D_{\rm str}N^{-(2m+1)},&
 D_{\rm str}&=(2\pi b/c)\lambda^{-2m},\\
 \norm{F_q'-F_0'}{J}&\geq(2\pi b/P)N^{-m}.
 \label{eq:strictN}
\end{align}

\subsection{Both one-sided calibrated priors}
The preceding oscillation about 1 is not admissible if $1$ is an endpoint. Let $\sigma=+1$, $d=C-1$ for $c=1<C$, and $\sigma=-1$, $d=1-c$ for $c<1=C$. Choose fixed
\[
 0<b\leq\min(1/2,KP/(8\pi)),\qquad s=1+\sigma b/q,\qquad
 w=2\pi qs/P.
\]
For harmonics $k=1,2$ take
\begin{align}
 F_{q,k}(t)&=st-\frac{\sigma b}{qkw}\sin(kwt),\\
 F_{q,k}'(t)&=1+\frac{\sigma b}{q}(1-\cos(kwt)),\\
 F_{q,k}''(t)&=\frac{2\pi\sigma bks}{P}\sin(kwt).
 \label{eq:side}
\end{align}
Both clocks obey $F_{q,k}(0)=0$ and $F_{q,k}'(0)=1$. Their common mean $s$ is not the derivative at zero. For
\begin{equation}
 q\geq q_{\rm side}:=\max(1,2b/d,2P/\ell),
 \label{eq:qside}
\end{equation}
the mean and derivative ranges are in $[c,C]$, $1/2\leq s\leq3/2$, and $|F_{q,k}''|\leq4\pi bs/P\leq3K/4$. The mean may depend on the pair $q$ without changing the prior, geometry, calibration or intervals.

The first echo is exactly $t+P/s$ in both worlds. For other shifts, set $T_j=t+S_j/s$. This reference lies in $[t,t+S_j/c]$ since $s\geq c$, including the slower negative branch. The full phase advance is $2\pi kq\alpha_j$; Lipschitz sine gives
\[
 |F_{q,k}(T_j)-F_{q,k}(t)-S_j|
 \leq \frac{b}{qkw}2\pi k\eta(q)=\frac{bP\eta(q)}{sq^2}.
\]
The harmonic factor cancels. The reference translation need not be a third admissible clock. Each actual inverse differs from it by at most $2bP\eta(q)/(cq^2)$ since the derivative is at least $c$ and $s\geq1/2$. Accordingly
\begin{equation}
 \norm{R[F_{q,1}]-R[F_{q,2}]}{E}
 \leq\frac{4bP}{c}\frac{\eta(q)}{q^2}.
 \label{eq:sideinv}
\end{equation}
The reference and genuine returning and half-trip clocks all belong to $D$; no clock evaluations beyond the legal domain are used.

The interval $J$ contains a point with $wt=\pi$ modulo $2\pi$, since $P/(qs)\leq2P/q\leq\ell$. At that point $\cos(wt)=-1$, $\cos(2wt)=1$; the derivative gap is $2b/q$, and it cannot be greater elsewhere. Substituting \eqref{eq:qcomp},
\begin{align}
 \norm{R[F_{q,1}]-R[F_{q,2}]}{E}&\leq D_{\rm side}N^{-(2m+1)},&
 D_{\rm side}&=(4bP/c)\lambda^{-2m},\\
 \norm{F_{q,1}'-F_{q,2}'}{J}&\geq2bN^{-m}.
 \label{eq:sideN}
\end{align}
This covers both signs even if $J$ is disjoint from 0.

\subsection{Every sufficiently small noise radius and metric conversion}
Use $i=\mathrm{str}$ or $\mathrm{side}$ as appropriate and put
\[
 N_i=\max(1,(q_i/\lambda^m)^{1/m}),\qquad
 \delta_0=\min\left(P/2,\frac{D_i}{2N_i^{2m+1}}\right).
\]
For every $0<\delta\leq\delta_0$ choose $x=(D_i/(2\delta))^{1/(2m+1)}$, $N=\lceil x\rceil$. Then $x\geq N_i$, $N\leq2x$ and $q\geq\lambda^m N^m\geq q_i$. The echo distance is at most $D_iN^{-(2m+1)}\leq2\delta$. The pair's channelwise arithmetic mean is a bounded datum compatible with either world; it need not be a genuine echo map. Triangle inequality forces at least half the derivative gap as error in one world on that same datum. Equations \eqref{eq:strictN} and \eqref{eq:sideN} yield
\begin{equation}
 B_-=\begin{cases}
 (\pi b/P)2^{-m}(2/D_{\rm str})^{r_m},&c<1<C,\\
 b\,2^{-m}(2/D_{\rm side})^{r_m},&c=1<C\text{ or }c<1=C .
 \end{cases}
 \label{eq:Bminus}
\end{equation}
The half-gap and rounding factors are included. No best-denominator spacing hypothesis or subsequence restriction is needed. The constants are sufficient and not an exact limiting minimax coefficient.

The pointwise conversion for $a$ is
\[
 C^{-2}|F_A'-F_B'|\leq|a_A-a_B|\leq c^{-2}|F_A'-F_B'|.
\]
For $a^2$ the mean-value factors lie between $2/C^3$ and $2/c^3$. The same compatible-fit upper and shared-midpoint lower arguments apply directly for either target, including unrestricted estimator outputs. This proves Theorem~\ref{thm:main}.

\section{Golden pair: narrower asymmetric aperture}\label{sec:gold}
Write $Q=\varphi P$ and $q=\mathrm{Fib}_k$, $p=\mathrm{Fib}_{k+1}$, $k\geq2$, starting $\mathrm{Fib}_0=0,\mathrm{Fib}_1=1$. The recurrence and Binet's identity give
\[
 p-\varphi q=(-1)^k\varphi^{-k},\qquad
 q\varphi^{-k}=\frac{1-(-1)^k\varphi^{-2k}}{\sqrt5}.
\]
The latter lies between $1/4$ and 1 for $k\geq2$. Thus for $h=pP-qQ$,
\begin{equation}
 P/(4q)\leq |h|\leq P/q,\qquad p+q\leq3q.
 \label{eq:fib}
\end{equation}
Successive denominators have ratio at most 2 and diverge. Use $p$ positive $P$ steps and $q$ negative $Q$ steps with the sign rule of Section~\ref{sec:upper}. The invariant strip is $[-Q,P]$: adding $P$ at a nonpositive sum preserves the bounds; subtracting $Q$ at a positive sum does likewise. The monotone tail ends at $h\in[-Q,P]$. Under \eqref{eq:goldap} the translated strip is in $X$ with spare margins, so all terms are legal exactly as before. Taylor's inequality gives
\[
 |g'(z)|\leq12C\epsilon q^2/P+MP/(2q).
\]
For $0<\epsilon\leq P$ choose the first Fibonacci denominator $q\geq(P/\epsilon)^{1/3}$; it is at most $2(P/\epsilon)^{1/3}$. Consequently
\[
 \norm{F_B'-F_A'}{J}\leq C(48C+MP/2)(\epsilon/P)^{1/3}.
\]
For larger $\epsilon$ this extends trivially, and at zero noise let $q$ diverge. The compatible-fit upper constant is $B_+=C(48C+MP/2)(2/P)^{1/3}$.

For the lower bound use the same calibrated clocks from Section~\ref{sec:lower} with Fibonacci $q$. Equation \eqref{eq:fib} gives $\eta(q)\leq1/q$; define $D^G_{\rm str}=2\pi b/c$, $D^G_{\rm side}=4bP/c$. Equations \eqref{eq:strictinv} and \eqref{eq:sideinv} bound the actual echo discrepancies by $D^G_i/q^3$. The global clocks are valid on the narrower aperture as well. For $0<\delta\leq\min(P/2,D^G_i/(2q_i^3))$, choose the first Fibonacci denominator $q\geq(D^G_i/(2\delta))^{1/3}$, within a factor 2 of the threshold. Shared midpoint data and the half-gap give respective lower constants
\[
 B_-^G=\begin{cases}
 \dfrac{\pi b}{2P}(2/D^G_{\rm str})^{1/3},&c<1<C,\\[2pt]
 \dfrac b2(2/D^G_{\rm side})^{1/3},&\text{one-sided}.
 \end{cases}
\]
The thresholds $q_i$ are \eqref{eq:qstr} or \eqref{eq:qside}. Metric conversion and degeneracies remain unchanged. This proves Theorem~\ref{thm:gold}. Neither aperture is asserted necessary or optimal.

\section{Finite echo menus and the advantage of exact feedback}\label{sec:adaptive-echo}

The preceding modulus treats complete return functions. We now ask whether
feedback in the choice of individual physical emissions improves the optimal
recovery exponent when the number of returns, rather than the number of
reflectors, is the resource. Throughout this section only, fix the golden
pair $P,Q=\varphi P$ of Theorem~\ref{thm:gold}, its asymmetric aperture
\eqref{eq:goldap} with $r_0>0$, the same fixed connected return domain $D$,
and the strict calibrated prior
\[
 F\in C^2(D),\quad F(0)=0,\quad F'(0)=1,\quad
 0<c<1<C,\quad c\le F'\le C,\quad |F''|\le K,\quad K>0 .
\]
Write $J=[u,v]$, $\ell=v-u>0$ and $E=[e_-,e_+]$ as before.
To avoid ambiguity with the reflector indexing in the continuum theorem,
denote the two channels here by their shifts $S=P,Q$, and write $R_S[F]$
for the genuine forward return \eqref{eq:echo} with that shift.

\subsection{Individual-query risks and results}

A predetermined menu is a list of $N\le n$ pairs $(t_i,S_i)$, with
$t_i\in E$ and $S_i\in\{P,Q\}$. Its observations are the exact numbers
$R_{S_i}[F](t_i)$. Repeated, clustered and doubly labeled emissions are
allowed, each label costing one return. In an adaptive experiment the next
such pair (or the decision to stop) is a deterministic function of the
previous exact returns and known parameters. At most $n$ individual
returns may be used on \emph{every} admissible clock, including all
preparatory measurements and repetitions. The clock is fixed throughout.
Define $\risk_n^{\mathrm{fix}}$ and $\risk_n^{\mathrm{ad}}$ as the infima,
over the respective menus or policies and deterministic estimators, of
$\sup_{F\in\mathcal F}\norm{\widehat f-F'}{J}$, with $\mathcal F$ restricted
as above. Exact arithmetic on observed numbers is uncharged. No derivative
of a return map, reflection timestamp, conformal coordinate or inverse-time
oracle is available.

This is reproducible controlled access to the same unknown physical clock:
an emission requested in a later query may have an earlier proper-time
coordinate than the preceding query. Such access requires reproducibility
or resetting of the calibrated scenario; it is not an irreversible
single chronological history and does not amount to sending a signal
backwards in time. The larger legal return domain is not an additional
emission aperture.

\begin{theorem}[Sharp predetermined power]\label{thm:echo-fixed}
There is a fixed $A_0>0$ such that for every $\epsilon>0$ there are
$a_\epsilon>0$ and $n_\epsilon$ with
\begin{equation}\label{eq:echo-fixed}
 a_\epsilon n^{-2/3-\epsilon}\le \risk_n^{\mathrm{fix}}
 \le A_0 n^{-2/3}\qquad(n\ge n_\epsilon).
\end{equation}
In particular $-\log\risk_n^{\mathrm{fix}}/\log n\to2/3$. This is a sharp
power, not a sharp multiplicative order.
\end{theorem}

\begin{theorem}[Sharp deterministic adaptive order]\label{thm:echo-ad}
There are fixed positive $a_1,A_1$ and $n_1$ such that
\begin{equation}\label{eq:echo-ad}
 a_1/n\le\risk_n^{\mathrm{ad}}\le A_1/n\qquad(n\ge n_1).
\end{equation}
Both bounds concern the same two fixed reflectors, strict prior, aperture,
uniform loss and hard individual-return budget as
Theorem~\ref{thm:echo-fixed}. The upper bound uses only actual forward
queries, including those used to approximate inverse steps.
\end{theorem}
Consequently, for every fixed $\epsilon>0$ and sufficiently large $n$,
\[
 \frac{a_\epsilon}{A_1}n^{1/3-\epsilon}
 \le \frac{\risk_n^{\mathrm{fix}}}{\risk_n^{\mathrm{ad}}}
 \le \frac{A_0}{a_1}n^{1/3}.
\]
Taking $0<\epsilon<1/3$ establishes divergence and taking logarithms gives
ratio exponent $1/3$. No unresolved subpower factor in the fixed-menu
risk is absorbed into a constant.

\subsection{Predetermined upper bound}

Differentiating the exact physical equation $F(R_S(t))=F(t)+S$ gives
(one-sided at the used endpoints)
\begin{align}
 R_S'(t)&=F'(t)/F'(R_S(t)),\
 R_S''(t)&=\frac{F''(t)-F''(R_S(t))(R_S'(t))^2}{F'(R_S(t))}.
\end{align}
Both arguments lie in $D$. Thus with $\lambda=c/C$ and
$H=(K/c)(1+(C/c)^2)$,
\begin{equation}\label{eq:echo-regular}
 \lambda\le R_S'\le\lambda^{-1},\qquad |R_S''|\le H.
\end{equation}
A $C^2$ function with second derivative bounded by $H$ differs from its
chord on $[l,r]$ by at most $H(x-l)(r-x)/2\le H(r-l)^2/8$:
subtract the chord and compare with the two quadratics having zero
endpoint values and second derivative $\pm H$.

Use $m_n=\lfloor n/2\rfloor\ge2$ equally spaced proper emissions per
channel, including both endpoints, with spacing $d=|E|/(m_n-1)$.
Two compatible clocks have the same interpolants and their complete
return-map distance is at most $Hd^2/4$. For the golden pair the actual
comparison of Section~\ref{sec:gold} gives, with
$M=K/c^2+CK/c^3$ and $e=\norm{R[F_A]-R[F_B]}{E}$,
\[
 \norm{F_A'-F_B'}{J}\le C(48C+MP/2)(e/P)^{1/3}.
\]
The bound includes $e=0$ and large $e$ by the inherited proof. Choosing
any compatible admissible clock by a fixed selection rule (and any
output on infeasible data) proves the upper bound in
\eqref{eq:echo-fixed}. This existence estimator need not be a
computationally efficient reconstruction. The legal signed word in
the continuum proof is a comparison of full functions, not a set of
known predetermined physical emission locations.

\subsection{All-menu lower bound: a calibrated background with short components}

Fix a real $b>1$ and use $h=n^{-b}$ in fixed clock units. Choose an integer
$k\ge2$ with $(b-1)(k-1)>1$, and put $L=2k$. Constants in this construction
may depend arbitrarily on $b,k,L$ but not on the menu or $n$. For a
fixed menu define $s(w)=w_1P+w_2Q$ on $\Z^2$, with axis unit vectors
$e_1,e_2$ corresponding to $S_1=P,S_2=Q$. Irrationality makes $s$ injective,
not a discrete orbit in the real line. For each real translate $z$,
call the undirected edge from $w$ to $w+e_j$ available if
\begin{equation}\label{eq:echo-available}
 \operatorname{dist}(z+s(w),Z_j)\le h,\qquad
 Z_j=\{F_A(t_i):S_i=S_j\}.
\end{equation}
Distance to the empty set is infinite. We first choose one background
$F_A$ for the entire menu such that no available graph, at any translate,
has a simple path of $L$ edges.

Choose a smooth compactly supported cutoff $\chi$ equal to one on an
open neighborhood of $E$. Consider
\[
 A_\mu(t)=t+\chi(t)\sum_{r=0}^{k-1}\mu_r t^{r+2},
 \qquad \mu\in[-\eta,\eta]^k .
\]
All cut-off monomials have bounded first and second derivatives; take
$\sigma>0$ less than half of $\min(1-c,C-1)$, and fixed $\eta>0$ small
enough that every member satisfies globally
$c+\sigma\le A_\mu'\le C-\sigma$, $|A_\mu''|\le K/2$.
The factor $t^2$ enforces both calibrations even if $0\notin E$.
Each clock equals identity outside a compact set and is a global
increasing diffeomorphism.

\begin{lemma}[Uniform calibrated anti-concentration]\label{lem:echo-anti}
For any fixed $d_*>0$, for pairwise $d_*$-separated $t_1,\ldots,t_k$
in $E$ and arbitrary real $a_2,\ldots,a_k$, uniform independent
coefficients $\mu_r\in[-\eta,\eta]$ satisfy
\[
 \Pr\bigl\{|A_\mu(t_i)-A_\mu(t_1)-a_i|\le2h,             2\le i\le k\bigr\}\le B_{k,d_*} h^{k-1}.
\]
\end{lemma}
\begin{proof}
The difference coefficient matrix has entries $t_i^{r+2}-t_1^{r+2}$,
$i=2,\ldots,k$, $r=0,\ldots,k-1$. It has full row rank: on distinct
nonzero times any prescribed values are realized by $t^2p(t)$ with
$\deg p\le k-1$, by polynomial interpolation of the divided values.
If one time equals zero, first lift the prescribed differences to
values with that coordinate zero, then interpolate the other $k-1$
divided values with degree at most $k-2$. Thus calibration never lowers
the difference rank. On the compact set of separated tuples the
maximum absolute $(k-1)$-minor is continuous and has a strictly
positive minimum $m_*$ (an empty tuple set is vacuous). Choose a
maximizing minor for the tuple, condition on the unselected
coefficient, and change variables in the other $k-1$ coefficients.
The preimage volume of the difference box of side $4h$ is at most
$(4h)^{k-1}/m_*$. Division by $(2\eta)^{k-1}$ and integration over
the conditioned variable proves the result.
\end{proof}

If any translate admits a simple path of length $L$, recenter its
first vertex to zero, absorbing the offset into $z$. There are at most
$4^L$ relative path shapes. Each traversed edge is distinct and each
lower vertex can serve as the lower endpoint of at most two edges.
Consequently at least $k$ distinct lower vertices occur; select $k$
of these and a corresponding traversed edge at each by a shape-only
rule. Their offsets $s_a$ lie in the lattice ball $\|w\|_1\le L$,
whose distinct offsets have a fixed minimum positive distance
$\Delta_L$. Availability entails some menu indices $i_a$ of the
appropriate labels with $|A_\mu(t_{i_a})-z-s_a|\le h$. For
$h\le\Delta_L/4$ the conformal sample locations differ pairwise by
at least $\Delta_L/2$; their physical times therefore differ by at least
$\Delta_L/(2C)$. No separation of the menu itself is imposed.
Eliminating $z$ by subtraction produces the $k-1$ conditions
\[
 |A_\mu(t_{i_a})-A_\mu(t_{i_1})-(s_a-s_1)|\le2h.
\]
There are at most $4^L n^k$ such shape and ordered-index choices;
tuples not meeting the forced separation can be omitted.
Lemma~\ref{lem:echo-anti} bounds the probability of their finite
union by
\[
 4^L B_{k,\Delta_L/(2C)} n^k h^{k-1}
 =4^L B_{k,\Delta_L/(2C)} n^{1-(b-1)(k-1)}\longrightarrow0 .
\]
This is a measurable finite superset of all bad-background events,
not a union bound over a continuum of translates. Hence for every
menu one can choose a single $F_A=A_\mu$ having no such path anywhere.
Every connected component of every available graph lies in the
lattice ball of radius $L-1$ about any of its vertices: otherwise
a shortest path would contain a simple prefix of length $L$.
This does not assert that the full orbit has discrete real spacing.
The coefficient distribution is solely a deterministic existence
argument; it introduces no experimental randomness.

\subsection{Smooth exact alias from a finite component equalizer}

Let $U_j$ be the union of intervals of radius $h/2$ around $Z_j$.
For a nonnegative smooth unit-mass mollifier $\rho$ supported in
$[-1/4,1/4]$, set $\rho_h(x)=h^{-1}\rho(x/h)$ and
$\theta_j=1_{U_j}*\rho_h$. Then $0\le\theta_j\le1$,
$\theta_j(z_i)=1$ at every $z_i\in Z_j$, and support lies at distance
at most $3h/4$ from $Z_j$. Also
$\norm{\theta_j^{(r)}}{\infty}\le
\norm{\rho^{(r)}}{L^1}h^{-r}$ for $r=1,2$, by the convolution
bound for an indicator. This is uniform in the number of samples,
including overlapping intervals, repeated samples and empty channels.

Use the fixed finite induced lattice ball $B_L=\{w:\|w\|_1\le L\}$.
For each edge with lower vertex $w$ and label $j$ take an independent
Bernoulli parameter $\theta_j(z+s(w))$. For an active edge subset
$\omega$, denote the root component by $C_0(\omega)$ and its weight
by $W_\omega(z)$, the product of the parameters for active edges and
their complements for inactive edges. For a smooth primitive $f$ define
\begin{equation}\label{eq:echo-equalizer}
 Tf(z)=\sum_\omega W_\omega(z)
 \frac1{|C_0(\omega)|}\sum_{w\in C_0(\omega)} f(z+s(w)).
\end{equation}
It is a finite smooth polynomial combination; the subset components
are fixed for each subset and the weights sum to one identically.
There are $4L^2$ edges, since each orientation contributes $2L^2$.
Every positive-weight root component is inside radius $L-1$ by the
background property. Enlarging the finite graph does not change
its mean: any active path belongs to the available graph, and all
extraneous edges can be integrated out.

At $z_i\in Z_j$ the edge $(0,e_j)$ is forced. For the evaluation at
$z_i+S_j$ recenter at $e_j$, so the new coordinate is $w'=w-e_j$ and
$z_i+S_j+s(w')=z_i+s(w)$. On the finite union of the two translated
radius-$L$ induced balls use the independent parameters given by
these common arguments. The marginal on each ball is precisely the
distribution in \eqref{eq:echo-equalizer}. In every positive-weight
outcome the two roots are connected by the forced edge, and their
common component lies inside both balls, including all its paths
from either root, by the absence of simple $L$-edge paths. Thus their
component averages have identical physical arguments. Taking the
two marginal expectations proves
\begin{equation}\label{eq:echo-equal}
 Tf(z_i+S_j)=Tf(z_i)\quad(z_i\in Z_j).
\end{equation}
This holds simultaneously, irrespective of loops or doubly labeled
samples. No discontinuous component selector or infinite graph
product is being differentiated.

Take the Fibonacci denominator $q$ and its consecutive numerator
$p$ as in \eqref{eq:fib}, so $|q\varphi-p|\le1/q$. For a fixed
small amplitude $\beta>0$ and unit pair $(a,d_1)$ set
\[
 f(z)=\beta q^{-2}\bigl(a\cos(2\pi qz/P)+d_1\sin(2\pi qz/P)\bigr),
 \qquad a^2+d_1^2=1 .
\]
For $w\in B_L$ the phase shift minus $2\pi(qw_1+pw_2)$ is
$2\pi w_2(q\varphi-p)$, of magnitude at most $2\pi L/q$.
The Lipschitz estimate for a unit sinusoid, also after differentiation,
gives for $r=0,1,2$,
\[
 |[f(z+s(w))-f(z)]^{(r)}|\le C_L\beta q^{r-3}.
\]
This bounds every subset mean minus $f$, even for zero weight.
The weights in \eqref{eq:echo-equalizer} are products of a fixed
number of factors whose derivatives of orders zero, one and two are
bounded by constants times $1,h^{-1},h^{-2}$. The product rule
(including terms with two distinct differentiated factors) and the
identity $\sum W_\omega=1$ yield constants $D_L$ with
\begin{equation}\begin{aligned}
 \norm{Tf-f}{\infty}&\le D_L\beta q^{-3},\\
 \norm{(Tf-f)'}{\infty}&\le D_L\beta(q^{-3}h^{-1}+q^{-2}),\\
 \norm{(Tf-f)''}{\infty}&\le
 D_L\beta(q^{-3}h^{-2}+q^{-2}h^{-1}+q^{-1}).
\end{aligned}\label{eq:echo-cost}\end{equation}
All constants are independent of the menu, background and orientation.
Select the first Fibonacci denominator $q\ge h^{-2/3}$; by the
bounded successive ratio it satisfies $q\le2h^{-2/3}$ at large $n$.
The three terms in the second-derivative bound are at most
$1,h^{1/3},h^{2/3}$. Adding the base curvature gives
$\norm{(Tf)''}{\infty}\le D_L'\beta$. The derivative correction is
$o(\beta/q)$ uniformly, since its relative bound is
$D_L(q^{-2}h^{-1}+q^{-1})\to0$, and
$\norm{(Tf)'}{\infty}=O_L(\beta/q)$.

For fixed background and $q$, $(Tf)'(0)$ is a real homogeneous
linear functional of the two coefficients. Choose a unit vector
in its kernel (any unit vector if the functional vanishes).
Set $g=Tf-Tf(0)$, so exactly $g(0)=g'(0)=0$ and
\eqref{eq:echo-equal} remains valid for $g$. Set
$F_B=F_A+g\circ F_A$. The chain rule gives
\[
 F_B'=(1+g'(F_A))F_A',\qquad
 F_B''=(1+g'(F_A))F_A''+g''(F_A)(F_A')^2 .
\]
Fix $\beta>0$ small enough that $C^2D_L'\beta\le K/4$.
For sufficiently large $n$, $C\norm{g'}{\infty}\le\sigma$ and
$\norm{g'}{\infty}\le1/2$; hence $c\le F_B'\le C$ and
$|F_B''|\le(3/2)(K/2)+K/4=K$. Both origin calibrations hold, and
$F_B$ is globally increasing onto $\R$ since $g$ is bounded.
The clocks restrict to the fixed legal $D$. Both can even be placed
in an arbitrarily small fixed $C^2$ neighborhood of identity by
reducing $\eta,\beta$ before taking the large-$n$ limit.

At any actual sample $t_i$ with shift $S_j$, put $z_i=F_A(t_i)$ and
$r_i=R_{S_j}[F_A](t_i)$. Equation~\eqref{eq:echo-equal} gives
\[
 F_B(r_i)-F_B(t_i)=S_j+g(z_i+S_j)-g(z_i)=S_j .
\]
Strict monotonicity makes $r_i$ exactly the true B-world inverse
return. This is one data-identical pair for the entire menu, not a
linearized residual or a collection of separately fitted clocks.

The interval $F_A(J)$ has length at least $c\ell$, hence contains
a full period $P/q$ at large $n$. Its maximum base derivative is
$2\pi\beta/(Pq)$ for every unit orientation. The uniform correction
bound gives
\[
 \norm{F_B'-F_A'}{J}\ge c\norm{g'}{F_A(J)}
 \ge\frac{c\pi\beta}{Pq}\ge\frac{c\pi\beta}{2P} h^{2/3}.
\]
Any deterministic estimate on the shared datum has worst error at
least half this distance. The thresholds and constants are uniform
over all menus with at most $n$ entries. Taking the infimum and
$b=1+3\epsilon/2$ proves the lower bound of
Theorem~\ref{thm:echo-fixed}. Taking logarithms and then letting
fixed $\epsilon$ decrease to zero proves the power limit. In
particular no $O(n^{-2/3-\gamma})$ for any fixed $\gamma>0$ is
possible. At $h$ proportional to $1/n$ the union estimate is
$O(n)$ for fixed $k$, not $o(1)$; allowing $k$ to grow changes the
minor, cutoff, probability and smoothing constants. Thus this proof
does not establish $\Theta(n^{-2/3})$ or any specified logarithmic
loss. Nor is this background chosen after an adaptive transcript:
the transcript may not be realizable by such a background.

\subsection{Bounded proper-time error for predetermined menus}

Let $\risk_n^{\mathrm{fix}}(\delta)$ allow an arbitrary additive error
of magnitude at most $\delta$ on each returned timestamp, with the
emissions known exactly and fixed in advance. For the grid above two
compatible clocks differ at nodes by at most $2\delta$; the
interpolants differ everywhere by at most that much, giving
$e\le2\delta+Hd^2/4$. The inherited golden comparison yields the
upper estimate below. The exact finite aliases still supply the
zero-error lower estimate. Independently use the strict lower
clocks from Section~\ref{sec:lower} with Fibonacci $q$:
$F_0=t$ and $F_q=t+\beta q^{-2}(1-\cos(2\pi qt/P))$, for a fixed
small positive $\beta$. The genuine continuum return discrepancy
is at most $2\pi\beta/(cq^3)$ by \eqref{eq:strictinv} and
\eqref{eq:fib}, while the derivative gap is $2\pi\beta/(Pq)$ for
large $q$. For $\delta>0$ small take the first Fibonacci denominator
above $(\pi\beta/(c\delta))^{1/3}$, within a factor two of that
threshold. The sampled midpoint vector is then within $\delta$
of either actual return vector, independently of the menu.
Triangle inequality gives a lower bound of order $\delta^{1/3}$.
With fixed positive model-dependent constants and for $n$ large,
$\delta$ small (including zero),
\begin{equation}\label{eq:echo-fixed-noise}
 \max\{a_\epsilon n^{-2/3-\epsilon},a_0\delta^{1/3}\}
 \le \risk_n^{\mathrm{fix}}(\delta)
 \le A_2(\delta+n^{-2})^{1/3}.
\end{equation}
Thresholds may depend on fixed $\epsilon$ but not jointly on $n,\delta$.
This is not a sharp joint multiplicative fixed-menu crossover result or a stochastic measurement theorem. The distinct noisy-adaptive experiment is treated in Section~\ref{sec:noisy-feedback}.

\subsection{Exact feedback: one charged forward residual per inverse step}

We now prove the upper half of Theorem~\ref{thm:echo-ad}.
Use the uniform bounds \eqref{eq:echo-regular} and a resolution
integer $q\ge2$. Query only the Q channel at the $q+1$ uniform
physical nodes
\begin{equation}\label{eq:echo-qgrid}
 t_i=e_-+id,\quad d=|E|/q,\qquad Y_i=R_Q[F](t_i),\quad 0\le i\le q.
\end{equation}
The $Y_i$ are strictly increasing and may lie outside $E$ in the
legal return domain. This single charged table serves every chart
and every inverse task.

\begin{lemma}[One additional forward probe]\label{lem:echo-inverse}
Given $y\in[Y_0,Y_q]$, one can compute a point in $E$ within
$D_1d^3$ of $R_Q[F]^{-1}(y)$, where $D_1=H^2/(8\lambda^2)$, using
the table \eqref{eq:echo-qgrid} and exactly one further forward
Q reading. No inverse oracle is assumed.
\end{lemma}
\begin{proof}
Find a bracket $[l,r]=[t_i,t_{i+1}]$ with
$Y_i\le y\le Y_{i+1}$, resolving ties deterministically.
Write $G=R_Q[F]$, $m=(Y_{i+1}-Y_i)/d\ge\lambda$,
$x^*=G^{-1}(y)$ for the proof only.
The known chord inverse $x_0=l+(y-Y_i)/m$ is in $[l,r]$ as is $x^*$.
The chord error bound gives $|G(x_0)-y|\le Hd^2/8$ and
$|x_0-x^*|\le Hd^2/(8\lambda)$. Request the one actual Q return
$G(x_0)$ and compute
\[
 x_1=\Pi_{[l,r]}\left(x_0+\frac{y-G(x_0)}{m}\right)
\]
where $\Pi$ denotes clipping. If $x_0=x^*$ the residual is zero.
Otherwise the quotient $D_*=(G(x_0)-G(x^*))/(x_0-x^*)$ and $m$
are both derivative values in the cell, so $|D_*-m|\le Hd$.
Clipping cannot increase distance to $x^*$, giving
\[
 |x_1-x^*|\le |x_0-x^*|\,|1-D_*/m|
 \le \frac{H^2}{8\lambda^2}d^3 .
\]
Endpoint targets may use the redundant counted query. Both $x_0$
and $x_1$ lie in $E$.
\end{proof}
This is a residual correction using a measured chord, not a
derivative measurement or Newton iteration with hidden oracle calls.
The target may be a previously computed number. Bracket lookup is
on the stored finite table and requires no further observations.
A fresh bisection for each target would introduce a logarithmic
cost; uncorrected chord inversion would in general lose an order
of accuracy. The shared grid and cubic error are central here.

\subsection{Bounded golden orbit and uniform mesh}

Put $B=P+Q$ and define known relative offsets
\begin{equation}\label{eq:echo-rotation}
 w_0=0,\qquad w_{i+1}=\begin{cases}w_i+P,&w_i\le0,\\
 w_i-Q,&w_i>0.\end{cases}
\end{equation}
The strip $(-Q,P]$ is invariant and both increments are congruent
to $P$ modulo $B$. Thus $w_i/B$ modulo one is the irrational
rotation by $\alpha=P/B=2-\varphi$. Take $q=\mathrm{Fib}_k$,
$k\ge3$, and $p=\mathrm{Fib}_{k+1}$. The inherited
\eqref{eq:fib} and recurrence give $|p-q\varphi|\le1/q$ and
$\gcd(p,q)=1$. Therefore $a_q=2q-p$ is coprime to $q$ and
$|\alpha-a_q/q|\le q^{-2}$.

For $1\le h_0<q$, let $m$ be an integer nearest $h_0\varphi$,
and $\psi=1-\varphi$. The nonzero integer
$(m-h_0\varphi)(m-h_0\psi)=m^2-mh_0-h_0^2$ has absolute value
at least one; $|m-h_0\psi|\le1/2+\sqrt5 h_0\le3h_0$. Thus
$\distz{h_0\alpha}=\distz{h_0\varphi}\ge1/(3h_0)$.
Any two offsets among the first $q$ are separated in the real
strip by at least $B/(3q)$ (real distance dominates circular distance).
For coverage, the rational rotation $ia_q/q$ modulo one is the
uniform $q$-grid in some order. Each irrational point differs from
its rational counterpart in circular distance by less than $1/q$.
Every circle point is within $3/(2q)$ of the irrational list, hence
every circular gap is at most $3/q$. Cutting at the strip seam
cannot increase internal gaps, and its extremes lie within the
same gap bound of the strip boundaries. In known sorted order,
\begin{align}
 \frac{B}{3q}&\le w_{(i+1)}-w_{(i)}\le\frac{3B}{q},\
 w_{(0)}&\le -Q+3B/q,\
 w_{(q-1)}&\ge P-3B/q .
 \label{eq:echo-mesh}
\end{align}
The signs and ordering of the offsets are known from integer
coefficients of $1,\varphi$ (compare signs and square opposing terms
in the representation by $1,\sqrt5$); no F-dependent calculation
is needed.

\subsection{Physical charts: legal forward emissions and accumulated drift}

For a physical anchor $t_*\in J$, set the orbit node $x_0=t_*$.
In this paragraph the $x_i$ are chart nodes, not the local variables
of Lemma~\ref{lem:echo-inverse}. For $0\le i\le q-2$ perform the
following transitions.
\begin{itemize}
\item If $w_i\le0$, request the P return at $x_i$ and set
$x_{i+1}=R_P[F](x_i)$.
\item If $w_i>0$, use Lemma~\ref{lem:echo-inverse} with target $y=x_i$
and set $x_{i+1}$ to the clipped corrected point. Its only new
measurement is the forward Q return at the computed chord emission.
\end{itemize}
The anchor is a chosen proper timestamp, not a measured conformal
value. Set $z_*=F(t_*)$ for proof only. The aperture gives
$z_*-F(e_-)\ge Q+cr_0$ and $F(e_+)-z_*\ge P+cr_0$; every ideal
coordinate $z_*+w_i$ has margin at least $cr_0$ in $F(E)$.
With $L_1=CD_1|E|^3$ and $\eta_q=L_1/q^2$, take $q$ large
enough that $\eta_q<cr_0/2$. We prove inductively
\begin{equation}\label{eq:echo-drift}
 x_i\in E,\qquad |F(x_i)-z_*-w_i|\le iCD_1d^3\le\eta_q .
\end{equation}
At $i=0$ this is exact. Denote the current mismatch by $e_i$.
In a positive transition the emission is legal by induction;
its returned conformal value is $z_*+w_{i+1}+e_i$, strictly inside
$F(E)$ by the strip margin. The physical return belongs to $E$
by strict monotonicity on $D$, and $e_{i+1}=e_i$.
In a negative transition the notional coordinate
$F(x_i)-Q=z_*+w_{i+1}+e_i$ is strictly inside $F(E)$.
There exists a unique $x^*\in E$ with that coordinate, and its
actual Q return is $x_i$. Thus $y=x_i$ is in the image of $E$
under $R_Q[F]$, so the stored actual table brackets the target.
The lemma's new emission and corrected point are both in $E$,
and the correction incurs conformal error at most $CD_1d^3$ by
$F'\le C$. This completes the induction. In particular the margin
works even when the approximate node's offset has the wrong sign
near zero. There is no assumption of cancellation of errors.
The accumulated drift is $O(q^{-2})$ in conformal coordinates,
strictly smaller than the minimum ideal spacing of order $q^{-1}$.
All actual emissions are in the fixed $E$; the proof-only true
inverse and conformal coordinates are never supplied to the policy.

\subsection{Stable slopes, coverage of arbitrary targets, and hard cost}

Reorder physical nodes by the known sorted labels. By
\eqref{eq:echo-mesh} and \eqref{eq:echo-drift}, for $q$ larger
than a fixed threshold (e.g. $q\ge\max(1,12L_1/B)$),
\[
 \frac{B}{6q}\le F(x_{(i+1)})-F(x_{(i)})\le\frac{4B}{q}.
\]
The physical ordering is therefore the same as the label ordering,
and the derivative prior gives
\begin{equation}\label{eq:echo-physical-spacing}
 \frac{B}{6Cq}\le x_{(i+1)}-x_{(i)}\le\frac{4B}{cq}.
\end{equation}
For $x\in[x_{(i)},x_{(i+1)}]$ use the data-computable piecewise
constant slope
\[
 \widehat f_*(x)=\frac{w_{(i+1)}-w_{(i)}}{x_{(i+1)}-x_{(i)}} .
\]
The unknown $z_*$ cancels. The true secant numerator differs by at
most $2\eta_q$ from the known difference, and the mean of the
$K$-Lipschitz derivative on a chord differs from its value at any
point of that chord by at most $K$ times its length. Thus
\begin{equation}\label{eq:echo-slope}
 |\widehat f_*(x)-F'(x)|\le
 \frac{2\eta_q}{x_{(i+1)}-x_{(i)}}+K(x_{(i+1)}-x_{(i)})
 \le\frac{12CL_1/B+4KB/c}{q}.
\end{equation}
Either adjacent chord at a knot is valid. The slope can be clipped
to $[c,C]$ without increased error.

To cover arbitrary fixed $J$, put $r=P/(4C)$ and partition $J$ into
$s=\max(1,\lceil\ell/(2r)\rceil)$ equal closed physical cells,
each of length at most $2r$, with midpoint anchors. Throughout
an assigned cell, $|F(x)-F(t_*)|\le P/4$. The chart extremes from
\eqref{eq:echo-mesh} and \eqref{eq:echo-drift} satisfy
\[
 F(x_{(0)})-z_*\le -Q+3B/q+\eta_q,\qquad
 F(x_{(q-1)})-z_*\ge P-3B/q-\eta_q .
\]
For $3B/q+\eta_q<P/2$ they straddle the entire relative interval
$[-P/4,P/4]$. Monotonicity brackets the physical cell, including its
endpoints, irrespective of the location of $J$ relative to zero.
Assign common endpoints by a deterministic convention. The count
$s$ depends only on the fixed model and target, not on $F,q,n$.

Reuse the same Q table in all charts. The actual count is
\begin{equation}\label{eq:echo-budget}
 q+1+s(q-1)\le(s+1)q+1 .
\end{equation}
Every transition uses at most one new individual forward return
(including all nominal inverse residuals); lookup, clipping and
known-offset sorting are computation. For all sufficiently large
$n$, select the largest Fibonacci denominator $q\ge2$ not
exceeding $(n-1)/(s+1)$. The next denominator is at most $2q$ and
exceeds the cut, giving $q>(n-1)/(2(s+1))$. All uniform thresholds
for drift, spacing and coverage eventually hold. Equation
\eqref{eq:echo-budget} ensures the hard cap in every admissible
world, and \eqref{eq:echo-slope} gives an upper bound
$2(s+1)(12CL_1/B+4KB/c)/(n-1)=O(n^{-1})$ for every such $n$,
not merely a denominator subsequence. For smaller budgets a
constant estimate suffices; a failure on infeasible data can
be defined to stop immediately without any extra queries.
This proves the upper part of Theorem~\ref{thm:echo-ad}.

\subsection{Matching adaptive lower bound on one fixed transcript}

Fix any deterministic policy of hard cap $n$. Run it on the
admissible identity clock $F_0(t)=t$ until it stops after $N\le n$
queries, with actual transcript $(t_i,S_i,r_i)$,
$r_i=t_i+S_i$. Cut $J$ at both endpoints, all distinct interior
$t_i,r_i$ and the origin if interior. At most $2N+1$ internal cuts
leave an open gap $(a,b)$ of length at least $\ell/(2n+2)$.
Let $m=(a+b)/2$, $d_0=(b-a)/4$ and
\[
 \xi(z)=\begin{cases}(1-z^2)^3,&|z|<1,\\0,&|z|\ge1,\end{cases}
 \qquad F_1(t)=t+\gamma d_0^2\xi((t-m)/d_0).
\]
Its compact support of the perturbation strictly inside the gap
avoids every measured endpoint and the origin. The pieces of
$\xi,\xi',\xi''$ join continuously; inside the support
$\xi'=-6z(1-z^2)^2$, $\xi''=-6+36z^2-30z^4$. The latter lies
between $-6$ and $24/5$, so both derivative suprema are bounded
by 6. Choose a fixed $\gamma>0$ with
$\gamma\le K/12$ and
$\gamma\le\min(1-c,C-1)/(3\ell)$.
Since $d_0\le\ell/4$, the curvature of $F_1$ is at most $K/2$
and its derivative deviation at most half the strict slack.
It is globally increasing, onto, $C^2$, and agrees with the
identity in a neighborhood of zero; its restriction to $D$
is admissible. For every entry of the reference transcript,
$F_1(r_i)-F_1(t_i)=r_i-t_i=S_i$, hence the true return of $F_1$
at that emission is exactly $r_i$. Induction from the identical
empty history forces the same next query, return, stop decision
and output on the two clocks. This is one fixed alternative chosen
before the actual experiment by inspecting the deterministic policy
on the reference clock; the nuisance is not modified as the
responses arrive. Early stopping and zero or repeated queries are
covered. There is no need to protect endpoints on unvisited
branches, because those branches cannot occur on the alternative.

At $m+d_0/2$ the magnitude of the derivative deviation is
$(27/16)\gamma d_0$, and $d_0\ge\ell/[8(n+1)]$. The common output
has error at least half the gap in at least one world. Infimizing
over all deterministic policies gives
\[
 \risk_n^{\mathrm{ad}}\ge\frac{27\gamma\ell}{256(n+1)}
 \ge\frac{27\gamma\ell}{512n}\qquad(n\ge1).
\]
This proves the lower part of Theorem~\ref{thm:echo-ad}. The
transcript argument, unlike the fixed-menu adversary, ensures
consistency with every adaptive decision, but does not extend by
itself to randomized policies.

\subsection{Positioning and limits of the finite-query results}

Direct smooth-function recovery from fixed point information, as
in Micchelli, Rivlin and Winograd \cite{micchelliRivlinWinograd},
already supplies classical interpolation and unsampled-gap
mechanisms. Here neither $F$ nor $F'$ is sampled: both endpoints
of the observed transport depend on the unknown clock. Gal and
Micchelli \cite{galMicchelli} describe classes in which sequential
observations do not improve order; their publisher abstract is
the basis of this comparison, not a claimed application of their
full hypotheses. Negative-adaptation principles for linear
information cannot simply be applied to the nonlinear exact return
$F^{-1}(F(t)+S)$. Likewise Sikorski's root-finding work
\cite{sikorski} (bibliographic abstract comparison) concerns
bisection optimality; repeated targets of one uniformly
well-conditioned $C^2$ map with a common measured grid are a
different task. Chord inversion and residual correction are
classical numerical techniques. Slater's gap theory \cite{slater}
is an arithmetic antecedent; the elementary rotation estimates
above do not introduce a new three-gap theorem.

The inherited boxcar and local two-radii comparisons in
Section~\ref{sec:context} remain valid. Johnstone and Raimondo
\cite{johnstone} treat periodic linear statistical deconvolution
with small divisors. Pensky and Sapatinas
\cite{penskySampling}, Theorem 3, Remark 3 and especially
Section 6 (the boxcar-specific discussion), treat discrete versus
continuous functional deconvolution, sampling in time and kernel
parameters, and statistical squared $L^2$ risk on Besov classes.
The latter is a particularly close sampling comparison but does
not supply the present exact nonlinear all-menu aliases or charged
physical feedback algorithm. Classical continuum uniqueness,
direct smooth recovery, small-divisor arithmetic, component
averaging and residual correction are not priority claims here.
The substantive result is the combination: calibrated
anti-concentration and exact smooth equalization exclude a
predetermined power greater than $2/3$, whereas one shared
forward table and bounded relative-clock transport attain sharp
adaptive order $n^{-1}$ in the same nonlinear physical experiment.
The targeted primary-source comparisons (and the explicitly
identified abstract-only comparisons) do not certify absence of
an equivalent result elsewhere.

All finite-query lower bounds use strict derivative slack, and
the separation uses the fixed golden pair and sufficient aperture.
No finite-menu result for the inherited one-sided priors or
arbitrary ratios is inferred. The metric quantities $a=1/F'$
and $a^2$ are uniformly bi-Lipschitz functions of $F'$ on $[c,C]$,
with the constants given in Section~\ref{sec:lower}; the same
compatible-pair and estimator arguments yield the respective
orders for those uniform losses (clip estimates to the derivative
range before transformation for the upper bounds). This is not
curvature reconstruction. This section's feedback theorem concerns exact returns; the distinct bounded-error adaptive guarantee is proved in Section~\ref{sec:noisy-feedback}. No randomized lower bound, finite-bit control, finite-shot or stochastic measurement result, minimum-aperture result, unknown geometry, or single irreversible chronological experiment is asserted.

\section{Sharp joint count and timing-precision law under deterministic feedback}
\label{sec:noisy-feedback}

The exact feedback theorem in Section~\ref{sec:adaptive-echo} and the
complete-function modulus in Theorem~\ref{thm:gold} do not by themselves
give a stable finite-query algorithm when each return is corrupted.
Here we keep the same physical experiment and prove the matching
joint count and timing-precision law. The new issue is that even a
strictly increasing measured grid can select the wrong inverse cell.

\subsection{Experiment and minimax statement}
Fix $P>0$, $Q=\varphi P$, $\varphi=(1+\sqrt5)/2$, the target $J=[u,v]$
with $\ell=v-u>0$, and the finite legal emission interval
$E=[e_-,e_+]$, $L=e_+-e_->0$. These are the calibrated shifts and proper
emission coordinates of Section~\ref{sec:model}. The physical metric
is $ds^2=-dt^2+a(t)^2dx^2$, with $F'=1/a$ and the stipulated passive
immediate comoving reflections. Fix $0<c<1<C$, $K>0$ and $r_0>0$.
The strict admissible class consists of
\[
 F\in C^2(D),\quad F(0)=0,\quad F'(0)=1,\quad
 c\le F'\le C,\quad |F''|\le K .
\]
The connected return domain $D$ contains $0,E$ and every
$[t,t+Q/c]$ for $t\in E$; we require the same asymmetric aperture
\[
 E\supset[u-Q/c-r_0,v+P/c+r_0].
\]
All objects here are fixed independently of the budget and noise.
For $S=P,Q$, write $G_S=R_S[F]$, so
$G_S(t)=F^{-1}(F(t)+S)$ and $S/C\le G_S(t)-t\le S/c$.
The true return, not necessarily its noisy report, belongs to $D$.
The return extension is not an additional emission aperture.

A deterministic policy knowing the model, $n$ and $\delta\ge0$ chooses
each $(t_i,S_i)\in E\times\{P,Q\}$ (or stops) from its previous measured
history. A single fixed $F$ governs all observations
\[
 Y_i=G_{S_i}(t_i)+\varepsilon_i,\qquad |\varepsilon_i|\le\delta.
\]
Errors can depend arbitrarily on the history and query, including
different errors at repeated emissions. Neither a distribution nor
consistency as a function of emission is assumed. Emission coordinates
are exact and controlled. Each actual forward return costs one,
including preparation and any repeated residual. There is no extra
reflection timestamp, conformal clock, derivative or inverse-map oracle.
A policy must stop after at most $n$ calls for every feasible history,
not merely on average. Computation on known numbers is uncharged.
Define
\begin{equation}\label{eq:noisy-risk}
 \risk_n^{\mathrm{ad}}(\delta)=
 \inf_{\pi,\widehat f}\sup_{F\in\mathcal F}
 \sup_{\substack{\text{feasible histories for }F,\pi\\
                         |\varepsilon_i|\le\delta}}
 \norm{\widehat f-F'}{J}.
\end{equation}
The infimum is over these deterministic policies and estimators,
with $\mathcal F$ restricted to the strict class above.
At $\delta=0$ this is $\risk_n^{\mathrm{ad}}$ of
Section~\ref{sec:adaptive-echo}. Reproducible access to the same
clock permits the next requested emission to have an earlier
proper coordinate; this is not a single irreversible chronology.

\begin{theorem}[Sharp deterministic noisy feedback]\label{thm:noisy-feedback}
There exist fixed $A_-,A_+>0$, $\delta_0>0$ and an integer $n_0$
depending only on the frozen model, such that simultaneously for
every integer $n\ge n_0$ and every $0\le\delta\le\delta_0$,
\begin{equation}\label{eq:noisy-main}
 A_-\max\{n^{-1},\delta^{1/3}\}
 \le \risk_n^{\mathrm{ad}}(\delta)
 \le A_+\max\{n^{-1},\delta^{1/3}\}.
\end{equation}
The same order holds for uniform loss on $a$ and $a^2$. Constants
are independent of the joint path, clock and error history; fixed
proper-time units are understood. This is a sharp multiplicative
order, not an exact numerical prefactor.
\end{theorem}

\subsection{True regularity and a robust inverse task}
Differentiating the exact equation $F(G_S(t))=F(t)+S$ on $E$ gives
\[
 G_S'=\frac{F'(t)}{F'(G_S(t))},\qquad
 G_S''=\frac{F''(t)-F''(G_S(t))(G_S')^2}{F'(G_S(t))}.
\]
All arguments belong to $D$. With $\lambda=c/C$ and
$H=(K/c)(1+(C/c)^2)$, we have
\begin{equation}\label{eq:noisy-regular}
 \lambda\le G_S'\le\lambda^{-1},\qquad |G_S''|\le H.
\end{equation}
These are true-map bounds, not measured derivatives. On a physical
cell $[l,r]$ of length $d$ the true chord error is at most
$Hd^2/8$: subtract the chord and bound its zero-endpoint difference
by $\pm H(t-l)(r-t)/2$. Derivatives are $H$-Lipschitz.

For integer $q\ge2$, make the $q+1$ charged Q-channel calls
\begin{equation}\label{eq:noisy-grid}
 t_i=e_-+id,\quad d=L/q,\qquad
 Y_i=G(t_i)+\varepsilon_i,\quad G=G_Q,\quad 0\le i\le q .
\end{equation}
This single stored grid serves all charts and inverse tasks. Impose
the known cutoff
\begin{equation}\label{eq:noisy-cutoff}
 q^3\delta\le P .
\end{equation}
When $q^2\ge4P/(\lambda L)$,
$Y_{i+1}-Y_i\ge\lambda d-2\delta\ge\lambda d/2>0$
for all histories. Strict measured order does not imply the measured
bracket contains the true root.

\begin{lemma}[One noisy forward residual]\label{lem:noisy-inverse}
Suppose $y$ is known, $Y_0\le y\le Y_q$, and the proof-only point
$x^*=G^{-1}(y)$ exists in $E$. Under the grid order and
\eqref{eq:noisy-cutoff}, one additional actual forward Q call
produces a computed point $x^+\in E$ with
\begin{equation}\label{eq:noisy-inverse-error}
 |x^+-x^*|\le D_1d^3+\delta/\lambda,qquad
 D_1=\frac{A[H(1+AL)+2\kappa L]}{\lambda},\quad
 A=\frac{H/8+\kappa L}{\lambda},\quad\kappa=P/L^3 .
\end{equation}
The constant is fixed, and true-root membership in the selected
measured cell is not required.
\end{lemma}
\begin{proof}
Choose adjacent $Y_i\le y\le Y_{i+1}$ deterministically (use the last
cell at $Y_q$). Set
\[
 m_{\rm raw}=(Y_{i+1}-Y_i)/d,\qquad
 b=t_i+(y-Y_i)/m_{\rm raw},\qquad
 m=\Pi_{[\lambda,\lambda^{-1}]}m_{\rm raw},
\]
where $\Pi_I$ is projection onto the closed interval $I$.
The raw chord inverse $b$ lies in $[t_i,t_{i+1}]$. Charge one
forward Q query at $b$, obtaining $Z=G(b)+\varepsilon_*$, and compute
\begin{equation}\label{eq:noisy-correction}
 x^+=\Pi_E\bigl(b+(y-Z)/m\bigr).
\end{equation}
No call at $x^+$ is implicit, and a call at an already queried
$b$ is still charged. Use the raw slope for the chord inverse,
the clamped slope only for the residual denominator, and project
onto the full $E$, not the selected cell.

Let $m_0=(G(t_{i+1})-G(t_i))/d\in[\lambda,\lambda^{-1}]$ be the true
chord slope. Projection toward an interval containing $m_0$ gives
$|m-m_0|\le 2\delta/d$. The measured interpolant equals $y$ at $b$;
its difference from the true interpolant is at most $\delta$ by
convex endpoint weights. Hence
\[
 |G(b)-y|\le Hd^2/8+\delta,\qquad
 |b-x^*|\le h=(Hd^2/8+\delta)/\lambda .
\]
The second estimate uses the derivative lower bound on the entire
$E$, even if $x^*$ is outside the selected cell. For $b\ne x^*$ let
$D_*=(G(b)-G(x^*))/(b-x^*)$; take $D_*=G'(b)$ otherwise.
By the mean value theorem $D_*$ and $m_0$ are derivative values
at points separated by at most $d+h$. Thus
$|D_*-m|\le H(d+h)+2\delta/d$. Before projection the correction
minus $x^*$ is exactly
\[
 (b-x^*)(1-D_*/m)-\varepsilon_*/m.
\]
Projection onto $E$ cannot increase distance to $x^*\in E$, so
\[
 |x^+-x^*|\le h[H(d+h)+2\delta/d]/\lambda+\delta/\lambda.
\]
Using $\delta\le\kappa d^3$, $d\le L$, one has $h\le Ad^2$,
$d+h\le(1+AL)d$, $2\delta/d\le2\kappa Ld$. Substitution proves
\eqref{eq:noisy-inverse-error}.
\end{proof}

The two premises of Lemma~\ref{lem:noisy-inverse} will be checked
separately below. Even a common positive timing offset can put
the true inverse to the right of a measured cell near a knot.
The contraction argument onto the exact bracket from
Lemma~\ref{lem:echo-inverse} would then be unjustified. Nor may the
clamped denominator be used in place of the raw slope in the
initial chord inverse, for the exact interpolation identity would
be lost. No averaging of fresh residuals is needed.

\subsection{Bounded golden labels and legal noisy physical charts}
Use the same known relative orbit as \eqref{eq:echo-rotation}:
write $B=P+Q$, $w_0=0$, and add $P$ if $w_i\le0$, subtract $Q$
otherwise. All labels lie in $(-Q,P]$, and both steps equal $P$
modulo $B$. For completeness, for $q=\mathrm{Fib}_k$, $k\ge3$,
$p=\mathrm{Fib}_{k+1}$, the recurrence and Binet identity give
$\gcd(p,q)=1$ and $|p-q\varphi|\le1/q$. Since
$\alpha=P/B=2-\varphi$, the rational increment $(2q-p)/q$ is
coprime and within $q^{-2}$ of $\alpha$.
For $1\le h_0<q$, take integer $m_0$ nearest $h_0\varphi$ and
$\psi=1-\varphi$. The nonzero integer
$(m_0-h_0\varphi)(m_0-h_0\psi)=m_0^2-m_0h_0-h_0^2$ has modulus
at least one; $|m_0-h_0\psi|\le\tfrac12+\sqrt5 h_0\le3h_0$.
Thus $\distz{h_0\alpha}\ge1/(3h_0)$ and distinct real labels are
at least $B/(3q)$ apart. The first $q$ rational orbit points are
a uniform circle grid; their irrational counterparts are within
circle distance $1/q$ (in units of $B$). Every circle point is
within $3/(2q)$ of the irrational list, hence gaps are at most
$3/q$ in those units. Cutting at the strip seam therefore gives
\begin{align}
 B/(3q)&\le w_{(i+1)}-w_{(i)}\le3B/q,\
 w_{(0)}&\le-Q+3B/q,\
 w_{(q-1)}&\ge P-3B/q.\label{eq:noisy-mesh}
\end{align}
Parentheses denote label-sorted order. The controller generates
and sorts known integer combinations of $P,Q$ exactly by the sign
of $a+b\varphi$ for integers $a,b$: use $2a+b+b\sqrt5$, comparing
squared opposing magnitudes if necessary. It never decides the branch
by the sign of a noisy physical displacement.

For each chosen proper anchor $t_*\in J$ start $x_0=t_*$. For
$i=0,\ldots,q-2$, do precisely one of the following.
\begin{itemize}
\item If $w_i\le0$, query P at $x_i$ and set $x_{i+1}$ to the
raw noisy return.
\item If $w_i>0$, take $y=x_i$ in Lemma~\ref{lem:noisy-inverse}
using the stored Q grid; set $x_{i+1}=x^+$ from
\eqref{eq:noisy-correction}. The one new call is forward Q at
the raw chord emission.
\end{itemize}
Define $z_*=F(t_*)$ for proof only and
$e_i=F(x_i)-z_*-w_i$ whenever $x_i\in E$. By the aperture,
$z_*-F(e_-)\ge Q+cr_0$ and $F(e_+)-z_*\ge P+cr_0$.
All ideal $z_*+w_i$ have conformal spare $cr_0$ in $F(E)$.
Put
\[
 L_1=CD_1L^3,\quad L_2=C/\lambda,\quad
 \eta_q=L_1/q^2+L_2q\delta\le M/q^2,\quad M=L_1+PL_2 .
\]
Take $q$ large enough that $M/q^2\le cr_0/2$ and
$P/q^3\le \lambda\rho/2$, where $\rho=cr_0/(2C)>0$.
Then $\delta<\lambda\rho\le\rho$. We prove inductively
\begin{equation}\label{eq:noisy-drift}
 x_i\in E,\qquad |e_i|\le iC(D_1d^3+\delta/\lambda)\le\eta_q .
\end{equation}
This holds for $i=0$. Assuming it at $i$, the notional next coordinate
$z_*+w_{i+1}+e_i$ is inside $F(E)$ with conformal spare at least
$cr_0/2$ at both ends. Its unique proper point is at distance
at least $\rho$ from both endpoints of $E$, since $F'\le C$.

In the P step the emission is legal by induction. Its actual true
return in $D$ has this notional conformal coordinate, so by
uniqueness it is the interior proper point in $E$. The raw noisy
report is still in $E$ since $\delta<\rho$. Therefore the increment
satisfies $|e_{i+1}-e_i|\le C\delta$.

In the Q step the notional value is $F(x_i)-Q$. Its proper point
$x^*\in E$ with margin $\rho$ has true forward Q return $y=x_i$:
the return exists by the domain condition, and uniqueness follows
from strict monotonicity. By \eqref{eq:noisy-regular},
\[
 y-G_Q(e_-)\ge\lambda\rho,\qquad G_Q(e_+)-y\ge\lambda\rho .
\]
The noisy endpoints thus still satisfy $Y_0<y<Y_q$, independently
of grid error signs. This verifies both inverse-lemma premises.
The raw chord probe is legal, its true return is in $D$, and
its noisy report is merely an arithmetic input (it may be outside
$D$; $F$ is never evaluated there). The corrected node is in $E$
and $|e_{i+1}-e_i|\le C(D_1d^3+\delta/\lambda)$ by
\eqref{eq:noisy-inverse-error} and the bound on $F'$ on the segment
between the corrected point and $x^*$. This proves
\eqref{eq:noisy-drift} in both branches, without cancellation.
The same grid works for every chart and every feasible history.
Neither ideal conformal coordinates nor true inverses are inputs
to the algorithm. Total accumulated drift is
$O(q^{-2}+q\delta)$, at most $M/q^2$ under the cutoff.

\subsection{Actual secants, coverage, and exact hard count}
Sort the computed nodes by their known labels. For $q\ge12M/B$,
\eqref{eq:noisy-mesh} and \eqref{eq:noisy-drift} give
\[
 B/(6q)\le F(x_{(i+1)})-F(x_{(i)})\le4B/q .
\]
Thus label order really is increasing physical order, with no ties.
The true physical spacings satisfy
\begin{equation}\label{eq:noisy-spacing}
 B/(6Cq)\le\Delta x_i:=x_{(i+1)}-x_{(i)}\le4B/(cq).
\end{equation}
On each chord $[x_{(i)},x_{(i+1)}]$ use
$\widehat f_*(t)=\Pi_{[c,C]}((w_{(i+1)}-w_{(i)})/\Delta x_i)$.
The true secant numerator differs by at most $2\eta_q$ from the
known numerator; the true secant slope differs from $F'(t)$ by at
most $K\Delta x_i$ since $F'$ is $K$-Lipschitz.
Clipping is nonexpansive toward the actual derivative, so
\begin{equation}\label{eq:noisy-secants}
 |\widehat f_*(t)-F'(t)|
 \le \frac{2\eta_q}{\Delta x_i}+K\Delta x_i
 \le \frac{12CL_1/B+4KB/c}{q}+(12CL_2/B)q^2\delta .
\end{equation}
Either chord works at a knot. This uses actual physical spacings,
not unobserved ideal inverse nodes.

For complete coverage put $r=P/(4C)$ and partition $J$ into
$s=\max(1,\lceil\ell/(2r)\rceil)$ equal physical cells of length
at most $2r$, with their midpoints as anchors. For an assigned
$t$ in the cell, $|F(t)-z_*|\le P/4$. The computed extreme nodes
satisfy
\[
 F(x_{(0)})-z_*\le-Q+3B/q+\eta_q,\qquad
 F(x_{(q-1)})-z_*\ge P-3B/q-\eta_q.
\]
For $3B/q+M/q^2<P/2$, these straddle the interval
$[-P/4,P/4]$ because $Q>P$. Monotonicity covers the entire cell,
including endpoints; use deterministic choices of cells and chords
at shared endpoints. The number $s$ depends only on the fixed model,
and no assumption that $0\in J$ is needed.

All $q+1$ common grid calls and all $s(q-1)$ transitions are charged,
including redundant residuals. There are precisely
\begin{equation}\label{eq:noisy-count}
 N=q+1+s(q-1)\le(s+1)q+1
\end{equation}
calls on each feasible history in the theorem's regime. No measurements
at the anchors, endpoint tests or implicit further forward calls
are made. For any integer budget let
\[
 U=\min\left\{\frac{n-1}{s+1},(P/\delta)^{1/3}\right\},
\]
with second term infinity for $\delta=0$. Select the largest
Fibonacci denominator $q\ge2$ not exceeding $U$. The next
denominator is at most $2q$ and exceeds $U$, so $U/2<q\le U$.
Equations \eqref{eq:noisy-cutoff} and \eqref{eq:noisy-count} follow.
A single integer $q_0\ge2$ suffices for all conditions
\[
 q^2\ge4P/(\lambda L),\quad M/q^2\le cr_0/2,\quad
 P/q^3\le\lambda\rho/2,\quad
 q\ge12M/B,\quad 3B/q+M/q^2<P/2
\]
whenever $q\ge q_0$. Choose $n_0$ large and $\delta_0$ small so
that $U\ge2q_0$ throughout the joint rectangle. For smaller budgets
or failed known thresholds a bounded constant estimate is allowed;
on infeasible data one may stop immediately upon a failed order,
range, legality or coverage check, without extra calls. The proof
excludes these failures on every feasible history in the rectangle.
By \eqref{eq:noisy-secants} and the cutoff the full estimate obeys
\[
 \norm{\widehat f-F'}{J}\le
 \frac{12CM/B+4KB/c}{q}
 \le 2(12CM/B+4KB/c)
 \max\{(s+1)/(n-1),(\delta/P)^{1/3}\}.
\]
This proves the upper bound of Theorem~\ref{thm:noisy-feedback}
for all such integers $n$ and noise radii, not just a balanced
path or a Fibonacci subsequence. Surplus calls need not be spent
in the noise-limited regime.

\subsection{Two lower bounds for the entire deterministic policy class}
\paragraph{Exact transcript.}
Fix any deterministic policy knowing $n,\delta$, including early
stopping and repeated queries. Zero errors are allowed for every
$\delta$. Run it at zero error on $F_0(t)=t$ until stopping, with
transcript $(t_i,S_i,r_i=t_i+S_i)$, $i\le N\le n$. Mark in $J$
its endpoints, all distinct interior emission and return coordinates,
and zero if interior. At most $2N+1$ interior cuts leave a gap
$(a,b)$ of length at least $\ell/(2n+2)$. Let $m=(a+b)/2$,
$h=(b-a)/4$, and define globally
\[
 \xi(z)=\begin{cases}(1-z^2)^3,& |z|<1,\\0,&|z|\ge1,\end{cases}
 \qquad F_1(t)=t+\gamma h^2\xi((t-m)/h).
\]
The bump support lies strictly inside the gap, away from all sampled
endpoints and zero. The joins of $\xi,\xi',\xi''$ are continuous;
inside the support $\xi'=-6z(1-z^2)^2$,
$\xi''=-6+36z^2-30z^4\in[-6,24/5]$, so both derivative bounds are 6.
Fix $0<\gamma\le\min\{K/12,\min(1-c,C-1)/(3\ell)\}$.
As $h\le\ell/4$, the derivative deviation is at most half the strict
slack and the curvature at most $K/2$. The clock is globally
increasing onto $\R$, $C^2$, agrees with identity near zero, and
restricts to the same $D$. Every reference entry obeys
$F_1(r_i)-F_1(t_i)=S_i$, so the unique actual return is exactly $r_i$.

Under zero errors in both worlds, equality of histories forces
the next query, response, stopping decision and eventual output
to coincide, by induction starting at the empty history. The
alternative is selected once by considering the fixed policy's
reference trajectory, not changed during observations; no matching
of unvisited branches is required. At $t=m+h/2$ the derivative
gap is $(27/16)\gamma h$ and $h\ge\ell/[8(n+1)]$. Half the gap
therefore gives for every policy, including policies designed to
exploit noisy histories,
\begin{equation}\label{eq:noisy-lower-n}
 \risk_n^{\mathrm{ad}}(\delta)\ge
 \frac{27\gamma\ell}{256(n+1)}\ge\frac{27\gamma\ell}{512n},
 \qquad n\ge1.
\end{equation}

\paragraph{Complete-map midpoint.}
Independently of any policy, fix $0<\beta\le KP^2/(4\pi^2)$ and
choose a Fibonacci denominator $q$ sufficiently large. Compare
\[
 F_0(t)=t,\qquad F_q(t)=t+\beta q^{-2}(1-\cos(2\pi qt/P)).
\]
Both origin calibrations hold; the derivative deviation is at most
$2\pi\beta/(Pq)$ and the second derivative at most $4\pi^2\beta/P^2$.
For $q\ge\max\{1,P/\ell,2\pi\beta/[P\min(1-c,C-1)]\}$
the clocks are admissible globally and on $D$ and a full sine
period fits in $J$. Their derivative distance is $2\pi\beta/(Pq)$.
The P returns coincide exactly at $t+P$. For Q, $T=t+Q$ belongs
to $D$ since $c<1$, and the consecutive Fibonacci numerator $p$
satisfies $|q\varphi-p|\le1/q$. The cosine is 1-Lipschitz, hence
\[
 |F_q(T)-F_q(t)-Q|\le2\pi\beta/q^3.
\]
The actual inverse satisfies $F_q(R_Q[F_q](t))=F_q(t)+Q$.
The lower derivative bound on the connecting segment in $D$ implies
\[
 \sup_{t\in E}|R_Q[F_q](t)-(t+Q)|\le2\pi\beta/(cq^3).
\]
This is an exact nonlinear return-map comparison on all legal
emissions, not a linearized or finite-menu relation.

For $\delta>0$ sufficiently small choose the first Fibonacci $q$
at least $(\pi\beta/(c\delta))^{1/3}$. It is at most twice this
threshold, and reducing $\delta_0$ ensures the admissibility
conditions. The complete echo maps differ by at most $2\delta$.
Define fixed common responses for both channels on all $E$ by
\[
 M_S(t)=\tfrac12(R_S[F_0](t)+R_S[F_q](t)).
\]
The deterministic strategy in world $j=0,q$ is the pointwise
error $M_S(t)-R_S[F_j](t)$ of magnitude at most $\delta$.
Both clocks and the entire response functions are fixed before
any policy runs. They agree as observations for every legal
query, not just on a previously selected transcript; induction
forces identical histories, stops and output under every
deterministic policy, regardless of $n$. The midpoint need not
itself be a physical echo map. The half derivative gap yields
\begin{equation}\label{eq:noisy-lower-delta}
 \risk_n^{\mathrm{ad}}(\delta)\ge\frac{\pi\beta}{Pq}
 \ge\frac{\pi\beta}{2P}\left(\frac{c}{\pi\beta}\right)^{1/3}
 \delta^{1/3}.
\end{equation}
At zero noise this lower component is zero. The minimax loss
dominates both separate mechanisms; taking the maximum with the
smaller positive constant proves the lower half of
\eqref{eq:noisy-main}. A single pair achieving both lower bounds
is not required.

For $f,g\in[c,C]$,
\[
 C^{-2}|f-g|\le|f^{-1}-g^{-1}|\le c^{-2}|f-g|,\qquad
 2C^{-3}|f-g|\le|f^{-2}-g^{-2}|\le2c^{-3}|f-g|.
\]
Apply these to the clipped estimator for upper bounds and to each
shared-output physical pair for lower bounds by triangle inequality.
This covers unrestricted metric estimators as well and proves the
remaining assertion of Theorem~\ref{thm:noisy-feedback}.

\subsection{Resource interpretation and scope}
The joint crossover for feedback is $\delta$ of order $n^{-3}$.
Equivalently, for a small target uniform error $\epsilon$, at
model-dependent matching constants one needs $n=\Omega(\epsilon^{-1})$
and $\delta=O(\epsilon^3)$, and $n$ of order $\epsilon^{-1}$ with
that precision suffices. At sufficiently large budget relative to
$\delta^{-1/3}$ the scheme reaches the complete-function noise floor
with only $O(\delta^{-1/3})$ actual calls. This is a resource law
for the stipulated worst-case information, not a cost for improving
a physical timestamp tolerance or an experimental prediction.

The predetermined exact power $2/3$ of
Theorem~\ref{thm:echo-fixed}, with its $\epsilon$-dependent lower
bound, is unchanged. Its noisy extension \eqref{eq:echo-fixed-noise}
is bounded below by the maximum of $a_\epsilon n^{-2/3-\epsilon}$
and $a_0\delta^{1/3}$, and above by $A_2(\delta+n^{-2})^{1/3}$;
the latter's crossover is $\delta$ of order $n^{-2}$, not a certified
sharp joint fixed-menu multiplicative rate. The exact feedback
risk-ratio power $1/3$ is not a uniform noisy risk-ratio assertion:
in the noise-limited regime both schemes can reach the same
noise-floor order. The exact-feedback proof remains valid separately.

For context, deterministic noisy information and joint
count--precision questions appear in Kacewicz and Plaskota
\cite{kacewiczPlaskota} for linear problems, and in the worst-case
formulation of Plaskota \cite{plaskotaNoisy}. Those linear frameworks
are relevant to radius-of-information lower bounds but their
nonadaptation conclusions cannot simply be imported for the nonlinear
physical return family here. Sikorski and Wo\'zniakowski
\cite{sikorskiWoz} distinguish residual from root criteria:
here true derivative conditioning, measured-range margins and
a common preparatory grid make one additional noisy residual
sufficient per target. Plaskota's random-information-noise work
\cite{plaskotaRandom} instead concerns statistical noise.
These comparisons use the examined introduction or abstract,
chapter overview, or publisher abstracts respectively, not a
verified application of full theorems or an exhaustive priority
search. The inherited rotation, optimal recovery and boxcar
references remain relevant in their stated settings. The
contribution is the joint sharp deterministic law for this
specific nonlinear forward information and legal physical aperture,
not a new general root-finding or small-divisor theorem.

We assume exact arithmetic and emission control, known $\delta$ and
calibrated fixed reflectors. We do not assert randomized-policy or
randomized-menu minimax lower bounds, stochastic or finite-shot risk,
finite-bit guarantees, unknown timing tolerance or noisy emission
control, one-sided finite-query priors, arbitrary shift ratios,
minimum aperture, moving or uncalibrated reflectors, or a single
irreversible chronological experiment. The prior supplies
$a\in C^1$, not general classical curvature regularity.
No curvature, dynamics, field-equation, apparatus feasibility or
general spacetime reconstruction claim follows.

\section{Reflector count and qualitative limits}\label{sec:count}
All $1<\alpha_j<2$ in \eqref{eq:design}, and rational independence follows from Lemma~\ref{lem:norm}. All shifts lie in $[P,2P)$, so a common $E,D$ as in Theorem~\ref{thm:count} suffice. The exact exponents are shown in Table~\ref{tab:exps}. The difference $r_{m+1}-r_m=1/[(2m+1)(2m+3)]$ is positive; dividing the upper estimate for $m+1$ by the positive lower for $m$ proves \eqref{eq:ratio}. The increase is not bought by a growing aperture or bigger upper radius. Counts compare different fixed geometries, not necessarily retaining all existing radii. No arbitrary-addition or optimal-design theorem is claimed. Constants and the valid noise threshold may deteriorate with dimension; $r_m\to1/2$ does not establish a dimension-uniform half-power modulus or a theorem for $m$ growing with $1/\delta$.
\begin{table}[ht]
\centering
\caption{Exact exponents for example designs; asymptotic orders, not finite-sample or apparatus precision forecasts.}
\label{tab:exps}
\begin{tabular}{clc}
\toprule
Reflectors & Shifts relative to $P$ & Exponent $r_m$\\
\midrule
2 & $1,\varphi$ & $1/3$\\
3 & $1,\theta_2,\theta_2^2$ & $2/5$\\
4 & $1,\theta_3,\theta_3^2,\theta_3^3$ & $3/7$\\
5 & $1,\theta_4,\ldots,\theta_4^4$ & $4/9$\\
$m+1$ & $1,\theta_m,\ldots,\theta_m^m$ & $m/(2m+1)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[One-reflector alias]\label{prop:one}
For one calibrated positive shift $P$ and any fixed positive-length $J$, every nondegenerate prior admits distinct normalized clocks with identical exact return function and differing derivatives on $J$, even with the entire real-line echo available.
\end{proposition}
\begin{proof}
For strict bounds use the existing strict pair with any fixed sufficiently large integer $q$. The first return is identical and the gap is $2\pi b/(Pq)>0$. For either endpoint prior the existing harmonics \eqref{eq:side} with sufficiently large fixed $q$ have identical first echo $t+P/s$ and derivative gap $2b/q>0$. Both pairs restrict to any common legal $D,E$. No additional arithmetic design or approximation is required.
\end{proof}
The one-channel deterministic risk thus has a positive lower bound even at zero noise in a nondegenerate prior. In the strict prior a finite set of commensurate shifts also admits an exact alias using a smooth periodic clock perturbation with a common fundamental period, normalized and scaled as in the strict pair.

\begin{proposition}[Sufficient exact two-length rigidity]\label{prop:irr}
Under the symmetric sufficient aperture \eqref{eq:aperture}, exact equality of maps for $P$ and $Q$ with irrational $Q/P$ implies equality of $F'$ on $J$, regardless of bad approximability.
\end{proposition}
\begin{proof}
Ordinary one-dimensional pigeonhole on fractional parts of integer multiples of $Q/P$ produces nonzero integer combinations $h_N$ of $P,Q$ of magnitude at most $P/N$. The greedy strip construction still works, and all comparator differences on legal edges vanish. Therefore $g(z+h_N)=g(z)$; as $h_N\to0$, differentiability forces $g'(z)=0$. The physical derivative follows from \eqref{eq:gder}.
\end{proof}
Adequate aperture is substantive. For distinct positive shifts under strict bounds take a short $E$ centered at 0 with length less than the minimum spacing between the elements of $\{0,S_0,\ldots,S_m\}$. The translates $E,E+S_j$ are pairwise disjoint. Choose a nonzero smooth compact interior bump $\psi$ in $E$ supported away from 0. Put
\[
 F(t)=t+\gamma\left(\psi(t)+\sum_j\psi(t-S_j)\right).
\]
A sufficiently small nonzero $\gamma$ preserves the strict bounds, $K>0$, and normalization. For every $t\in E$ the perturbation has equal values at $t,t+S_j$. Every true return therefore equals $t+S_j$, though $F'$ differs on the interior of $E$ from the flat reference. This is an exact alias for some short apertures, not a minimum-aperture characterization or a new gate.

\section{Joint recovery with unknown stationary reflectors}
\label{sec:unknown-reflectors}

The preceding results stipulate the comoving coordinate radii. We now
remove that information for two labeled stationary comoving reflectors,
but retain the calibrated source clock and common spatial convention.
This is a complete-function inverse problem: it neither changes the
known-radius hypotheses of the preceding theorems nor grants access to
unmeasured reflection clocks.

\subsection{Physical model, prior and risks}

Use the homogeneous metric and conformal clock of \eqref{eq:metric}, with
light speed one. Here fix the entire-line strict prior
\begin{equation}\label{eq:unk-prior}
 F\in C^2(\R),\quad F(0)=0,\quad F'(0)=1,\quad
 0<c<1<C,\quad c\le F'\le C,\quad |F''|\le K,\quad K>0 .
\end{equation}
The two positive labeled round-trip conformal shifts $P,Q$ are unknown;
the reflectors have comoving coordinate radii $P/2,Q/2$. These are also
their proper spatial distances from the source at $t=0$, since $a(0)=1$.
They are not instantaneous radar distances. For either label $S=P,Q$,
integrating $dx/dt=\pm F'(t)$ on the outward and inward legs gives
\begin{equation}\label{eq:unk-echo}
 \begin{gathered}
 H_S[F](t)=F^{-1}(F(t)+S/2),\\
 R_S[F](t)=F^{-1}(F(t)+S),\\
 t<H_S[F](t)<R_S[F](t),\\
 S/C\le R_S[F](t)-t\le S/c .
 \end{gathered}
\end{equation}
The lower slope makes $F$ onto $\R$, so these are unique genuine
physical inverses on the entire line. Reflection is stipulated to be
immediate, passive and unobstructed, with no unknown delay or motion.
Only the source proper-time return functions are observed.

Fix $0<s\le B<\infty$, a common compact shift set $\mathcal T\subset[s,B]$,
and a compact set $\mathcal A$ of positive uniformly badly approximable
ratios, containing $\varphi=(1+\sqrt5)/2$. Write
$r_{\min}=\min\mathcal A>0$, $r_{\max}=\max\mathcal A<\infty$ and require
\begin{equation}\label{eq:unk-ba}
 \distz{qr}\ge \kappa/q
 \quad(q\in\mathbb N,\ r\in\mathcal A),
 \qquad 0<\kappa\le 1/2.
\end{equation}
The known admissible geometry set is
\[
 \mathcal G=\{(P,Q)\in\mathcal T^2: Q/P\in\mathcal A\}\ne\varnothing,
 \qquad
 \mathcal A_{\rm feas}=\{Q/P:(P,Q)\in\mathcal G\}.
\]
In particular, $\mathcal A_{\rm feas}$ is compact but need not contain
$\varphi$. No independent measurement of either radius is supplied.
The interval prior is the special case $\mathcal T=[s,B]$.

Fix $J=[u,v]$ with $u\le0\le v$, $\ell=v-u>0$, and a finite common
emission aperture $E=[e_-,e_+]$. Our sufficient aperture is, for fixed
$r_0>0$,
\begin{equation}\label{eq:unk-aperture}
 \begin{gathered}
 J_*=[u,\max(v,B/c)],\\
 E\supset[u-B/c-r_0,\ \max(v,B/c)+B/c+r_0].
 \end{gathered}
\end{equation}
In particular, $E\supset[u-2B/c-r_0,v+2B/c+r_0]$ suffices.
The enlargement beyond $J$ covers the absolute-scale estimates below
even for short $J$. It is not asserted to be minimal. The return domain
is $\R$; the return need not be an emission in $E$.

Put $\mathcal M=(F,P,Q)$ and
$\mathbf R[\mathcal M]=(R_P[F],R_Q[F])$ on $E$, with the components
identified by their labels, not by known numerical shift values.
Data are arbitrary real bounded pairs $Y$ satisfying
$\norm{Y-\mathbf R[\mathcal M]}{E}\le\delta$, where the norm is the
maximum of the two uniform norms. For each target $T(\mathcal M)$
define its deterministic minimax risk by
\begin{equation}\label{eq:unk-risk}
 \risk_T(\delta)=\inf_{\widehat T}\sup_{\mathcal M}
 \sup_{\norm{Y-\mathbf R[\mathcal M]}{E}\le\delta}
 d_T(\widehat T(Y),T(\mathcal M)).
\end{equation}
The supremum is over \eqref{eq:unk-prior} and $\mathcal G$. The targets
are $f=F'|_J$, $L_P=P/2$, $L_Q=Q/2$, their joint tuple, and $r=Q/P$.
Use uniform norm for $f$, absolute difference for scalars, and
maximum loss for the joint tuple (fixed units throughout).
The two radius target alone can likewise use maximum loss. Estimators
know the prior, aperture and tolerance, not the actual geometry.
No noise distribution, continuity of $Y$, extra clock measurement
or finite-reading model is assumed.

\begin{theorem}[Unknown-reflector complete-function recovery]
\label{thm:unk-joint}
Under \eqref{eq:unk-prior}--\eqref{eq:unk-aperture}, for every nonempty
$\mathcal G$ as above,
\begin{equation}\label{eq:unk-joint}
 \risk_f(\delta)=\Theta(\delta^{1/3}),\qquad
 \risk_{\rm joint}(\delta)=\Theta(\delta^{1/3})
 \quad(\delta\downarrow0).
\end{equation}
The same sharp local metric order holds for $a$ and $a^2$.
Each individual radius has upper risk $O(\delta^{1/3})$; both have
matching lower risk under the following sufficient scale condition:
there are $(P_0,Q_0)\in\mathcal G$, $\tau>0$ and
$\sigma\in\{-1,1\}$ such that
\begin{equation}\label{eq:unk-scale}
 ((1+\sigma\lambda)P_0,(1+\sigma\lambda)Q_0)\in\mathcal G
 \qquad(0\le\lambda\le\tau).
\end{equation}
This is not claimed necessary for arbitrary compact priors.
The relative ratio satisfies the uniform upper bound
\begin{equation}\label{eq:unk-ratio-upper}
 \risk_r(\delta)\le 2 L_r\delta,qquad
 L_r=\frac{C(1+r_{\max})}{s}.
\end{equation}
All targets are identified at zero noise on their stated domains.
The constants and a positive small-noise threshold can depend on the
fixed prior and intervals but not on the true clock, true geometry
or noise. The powers are matched asymptotic orders, not exact
minimax prefactors.
\end{theorem}

\begin{theorem}[Relative geometry and the prior gap modulus]
\label{thm:unk-ratio}
For the same experiment write
\begin{equation}\label{eq:unk-gap}
 \omega(h)=\max\{ |r-r'|:r,r'\in\mathcal A_{\rm feas},                         |r-r'|\le h\},\qquad h\ge0.
\end{equation}
In the interval prior $\mathcal T=[s,B]$, put
$G_{\rm lip}=s\max(1,r_{\min}^{-2})$. Then
\begin{equation}\label{eq:unk-gap-bounds}
 \tfrac12\omega(2\delta/G_{\rm lip})\le \risk_r(\delta)
 \le \omega(2L_r\delta).
\end{equation}
In particular $\risk_r(\delta)=\Theta(\delta)$ if and only if there
exist $k,h_0>0$ such that for every $0<h\le h_0$ there are feasible
ratios with gap in $[kh,h]$. For arbitrary compact $\mathcal T$ the
upper bound in \eqref{eq:unk-gap-bounds} remains valid. The lower
argument then requires actual admissible geometry pairs, not merely
ratio gaps; the interval-prior equivalence is not asserted in that
generality.
\end{theorem}

\subsection{Exact unequal-shift comparison on a common legal strip}

For two admissible worlds $\mathcal M_A,\mathcal M_B$ write
$\epsilon=\norm{\mathbf R[\mathcal M_A]-\mathbf R[\mathcal M_B]}{E}$,
$h=F_B\circ F_A^{-1}$, $X=F_A(E)$ and $z=F_A(t)$. Channel shifts
$S_A,S_B$ refer to the same label, and may be different. By
\eqref{eq:unk-echo}, at every common emission $t\in E$,
\begin{align}
 h(z+S_A)-h(z)-S_B
 &=F_B(R_{S_A}[F_A](t))-F_B(t)-S_B\notag\\
 &=F_B(R_{S_A}[F_A](t))-F_B(R_{S_B}[F_B](t)).
 \label{eq:unk-compare}
\end{align}
Consequently
\begin{equation}\label{eq:unk-residual}
 |h(z+S_A)-h(z)-S_B|\le C\epsilon\qquad(z\in X).
\end{equation}
This is an exact nonlinear comparison of proper-time returns, not
a comparison of noisy derivatives, nor an assumption of common shifts.
The normalization yields $h(0)=0$, $h'(0)=1$. Globally,
\begin{align}
 h'(F_A(t))&=F_B'(t)/F_A'(t),\notag\\
 h''(F_A(t))&=\frac{F_B''(t)}{F_A'(t)^2}
            -\frac{F_B'(t)F_A''(t)}{F_A'(t)^3},\notag\\
 |h''|&\le M:=K/c^2+CK/c^3,\qquad 0<h'\le C/c .
 \label{eq:unk-derivatives}
\end{align}
For $t\in J_*$ the two proper-time points $t\pm(B/c+r_0)$ are in $E$.
Integrating $F_A'\ge c$ gives $[z-B,z+B]\subset X$ with
spare margin $cr_0$ at both ends. This holds also at the reference base
$z=0$. Moreover
\begin{equation}\label{eq:unk-scale-interval}
 F_A^{-1}([0,B])\subset[0,B/c]\subset J_* .
\end{equation}
In particular, the second comparison world need not return within $E$;
its true return always exists on the entire line.

For any integer $N\ge1$, pigeonhole the $N+1$ fractional parts of
$j r_A$, $0\le j\le N$, in $N$ half-open bins, where $r_A=Q_A/P_A$.
A collision gives integers $1\le q\le N$, $p$ with
$|q r_A-p|\le1/N$. Since
$\kappa/q\le\distz{qr_A}\le |qr_A-p|$, one has
$q\ge\kappa N$. For $N\ge N_0:=\lceil2/r_{\min}\rceil+2$, also
$p\ge1$. Put
\begin{equation}\label{eq:unk-word-scale}
 \begin{gathered}
 d=pP_A-qQ_A,\quad
 s\kappa/N\le |d|\le B/N,\\
 n_w=p+q\le D_w N,\quad D_w=r_{\max}+2 .
 \end{gathered}
\end{equation}
The bound on $p$ follows from $p\le r_{\max}N+1/N$.
The displacement can have either sign, and is never zero.

Order the $p$ positive $P_A$ steps and the $q$ negative $Q_A$ steps
as follows. While both types remain, add the positive step if the
partial sum $w\le0$, and the negative step otherwise. The interval
$[-Q_A,P_A]$ is invariant under this rule. Once one type is exhausted,
all remaining nodes move monotonically from the current node to $d$.
Since both lie in $[-B,B]$, every node lies in that fixed strip,
regardless of $N$, either exhaustion order, or the sign of $d$.
Translate the strip by any $z\in F_A(J_*)$. For each positive edge use
\eqref{eq:unk-residual} at its start; for each negative edge use the
forward $Q$-channel relation at its lower endpoint and reverse its
sign. Both endpoints are in $X$, so all corresponding proper emissions
are legal. No noisy map is iterated, and no backwards signal is
requested. Telescoping the exactly evaluated comparisons gives
\begin{equation}\label{eq:unk-telescope}
 |h(z+d)-h(z)-(pP_B-qQ_B)|\le n_w C\epsilon .
\end{equation}

\subsection{Calibrated two-chord cancellation and absolute scale}

Unlike the single-chord known-shift estimate \eqref{eq:tay},
\eqref{eq:unk-telescope} contains an unknown signed sum of the
other world's shifts. Use precisely the same signed word at $z=0$.
The constant $pP_B-qQ_B$ cancels, leaving
\[
 |[h(z+d)-h(z)]-[h(d)-h(0)]|\le 2D_w NC\epsilon .
\]
Taylor's integral remainder is bounded by $M d^2/2$ for either sign
of $d$ at each base. Since $h'(0)=1$, the two remainders together
cost at most $M d^2$. Dividing by $|d|$ and using
\eqref{eq:unk-word-scale} yields
\begin{equation}\label{eq:unk-chord}
 |h'(z)-1|\le \frac{2D_w C\epsilon N^2}{s\kappa}
               +\frac{MB}{N}\qquad(z\in F_A(J_*)).
\end{equation}
For $0<\epsilon\le s/N_0^3$, let
$x=(s/\epsilon)^{1/3}$, $N=\lceil x\rceil$, so $N\ge N_0$ and
$x\le N\le2x$. With $H_u=8D_w C/\kappa+MB$,
\begin{align}
 \sup_{F_A(J_*)}|h'-1|&\le H_u(\epsilon/s)^{1/3},\notag\\
 \norm{F_B'-F_A'}{J_*}&\le C H_u(\epsilon/s)^{1/3}.
 \label{eq:unk-metric-upper}
\end{align}
At $\epsilon=0$ take $N\to\infty$ in \eqref{eq:unk-chord}.
For larger errors a fixed enlarged constant covers the prior's trivial
diameter. The second line includes the necessary factor $F_A'(t)$
from \eqref{eq:unk-derivatives}.

Apply the comparison at $z=0$ for each $S=P,Q$. By
\eqref{eq:unk-scale-interval}, $[0,S_A]\subset F_A(J_*)$, so integrating
the first line of \eqref{eq:unk-metric-upper} along that interval gives
\begin{equation}\label{eq:unk-scale-upper}
 |S_B-S_A|\le C\epsilon+|h(S_A)-S_A|
 \le C\epsilon+B H_u(\epsilon/s)^{1/3}.
\end{equation}
For zero error it gives equality of both shifts. Control on a short
$J$ alone would not justify this integration; it is the reason for
the explicit enlargement \eqref{eq:unk-aperture}.

Choose by a fixed rule any admissible model whose exact labeled
functions fit $Y$ within $\delta$. For feasible data such a model
exists because the true model fits; outputs on infeasible data may
be arbitrary. Two fits have $\epsilon\le2\delta$. Using one and the
same fit for all targets proves the simultaneous upper estimates
of Theorem~\ref{thm:unk-joint}, with each radius error half its
shift error. This is an existence estimator; no efficient search
or finite-reading reconstruction is asserted.
The pointwise transformations $x\mapsto1/x$ and $x\mapsto1/x^2$
are bi-Lipschitz on $[c,C]$, with respective derivative
magnitude ranges $[C^{-2},c^{-2}]$ and $[2C^{-3},2c^{-3}]$.
They transfer these upper estimates and the midpoint lower estimates
below to $a$ and $a^2$. The normalization also determines $F$ on $J$
from its derivative there, with compatible-fit primitive error
at most $\max(|u|,|v|)$ times the derivative error; no sharp primitive
rate or uniqueness outside the covered interval is claimed.

\subsection{Relative geometry from the long-word drift}

Do not subtract the calibrated chord for this target. By the
unsubtracted \eqref{eq:unk-telescope} at zero and the global bound on
$h'$,
\[
 |pP_B-qQ_B|\le (p+q)C\epsilon+(C/c)|d|.
\]
Dividing by $q$ and sending $N\to\infty$ gives $p/q\to r_A$,
$q\ge\kappa N\to\infty$, and $|d|/q\to0$. Hence
\begin{equation}\label{eq:unk-ratio-drift}
 |r_A P_B-Q_B|\le C(1+r_A)\epsilon,\qquad
 |r_A-r_B|\le L_r\epsilon .
\end{equation}
The unknown signed sum can grow without bound in the second world.
Only the first world's partial sums are used as emission coordinates;
the second-world residual uses a genuine single return from that
same proper emission. No bounded second-world itinerary is assumed.
This limit concerns the comparison of complete functions on the
fixed aperture; it is not a sequence of actual measured trajectories.
The ratio estimate alone could use irrational convergents without a
uniform BA constant. Quantitative BA is needed for the uniform
cubic-root estimates. Applying \eqref{eq:unk-ratio-drift} to two fits
proves \eqref{eq:unk-ratio-upper}, including exact ratio identification.

\subsection{Matching calibrated lower pairs at every small noise radius}

First assume the common-scale segment \eqref{eq:unk-scale}. For its
fixed pair put $r=Q_0/P_0$, and take a fixed nonzero $b$ of sign
$\sigma$ satisfying
\[
 |b|\le \min\{KP_0/(2\pi),\tau/2,d_\sigma/4\},\qquad
 d_+=C-1,\quad d_-=1-c .
\]
For integer $q\ge1$ and $w=2\pi q/P_0$ define the two worlds
\begin{align}
 F_A(t)&=t,& (P_A,Q_A)&=(P_0,Q_0),\notag\\
 F_B(t)&=(1+b/q)t-\frac{bP_0}{2\pi q^2}\sin(wt),
 & (P_B,Q_B)&=(1+b/q)(P_0,Q_0).
 \label{eq:unk-scaled-pair}
\end{align}
Both calibrations hold exactly, since
\[
 F_B'=1+(b/q)(1-\cos wt),\qquad
 F_B''=(2\pi b/P_0)\sin wt .
\]
For $b>0$ the derivative lies in $[1,1+2b/q]$; for $b<0$ it
lies in $[1-2|b|/q,1]$. The curvature bound, strict positive slope
and shift admissibility hold globally. The ratio is exactly $r$
in both worlds. If $q\ge P_0/\ell$, a whole period fits in $J$, so
\begin{equation}\label{eq:unk-scaled-gaps}
 \begin{gathered}
 \norm{F_B'-F_A'}{J}=2|b|/q,\\
 |L_{P,B}-L_{P,A}|=|b|P_0/(2q),\\
 |L_{Q,B}-L_{Q,A}|=|b|Q_0/(2q).
 \end{gathered}
\end{equation}
The affine increment changes both physical radii, but the sine
term cancels the added slope at the calibrated origin. Thus this
is not a change of spatial convention in an uncalibrated clock.

For every emission, $F_B(t+P_0)-F_B(t)=P_B$, so the first genuine
return equals $t+P_0$. For $T=t+Q_0$ the affine increment is exactly
$Q_B$ and the residual is a sine difference. By periodicity and
the 1-Lipschitz bound on sine,
\[
 |F_B(T)-F_B(t)-Q_B|
 \le \frac{|b|P_0}{q^2}\distz{qr}.
\]
The true second return solves $F_B(R_{Q_B}[F_B](t))=F_B(t)+Q_B$.
The slope bound on the interval between $T$ and that return yields
\begin{equation}\label{eq:unk-lower-echo}
 |R_{Q_B}[F_B](t)-(t+Q_0)|
 \le \frac{|b|P_0}{cq^2}\distz{qr}
 \qquad(t\in\R).
\end{equation}
Both legs are legal by \eqref{eq:unk-echo}; this is an estimate of actual
inverse times, not of a first-order perturbation of the flight time.

For every sufficiently small $\delta>0$ choose
\[
 D_0=|b|P_0/c,\qquad x=(D_0/(2\delta))^{1/3},
 \qquad N=\lceil x/\kappa\rceil .
\]
Reduce the fixed noise threshold to make $x\ge\max(1,P_0/\ell)$.
The pigeonhole argument already given provides
$\kappa N\le q\le N$, $\distz{qr}\le1/N\le1/q$, so
$x\le q\le (1+1/\kappa)x$. By \eqref{eq:unk-lower-echo} the
actual complete labeled maps differ by at most $D_0/q^3\le2\delta$.
For the golden pair one may instead take the first Fibonacci
denominator $q\ge x$, since \eqref{eq:fib} implies
$\distz{q\varphi}\le1/q$ and successive distinct denominators have
ratio at most 2. Write $A_q=1+1/\kappa$ (or $A_q=2$ for the golden
choice); this is a fixed factor bounding $q/x$, not a growing
quantity.

The channelwise arithmetic mean of the two actual map tuples is
one common noisy observation at tolerance $\delta$, whether or not
it is itself a genuine map tuple. Triangle inequality, even for
unrestricted estimator outputs on that datum, forces at least half
the separation for each target in one world. Thus
\begin{equation}\label{eq:unk-scaled-lower}
 \begin{aligned}
 \risk_f(\delta)&\ge \frac{|b|}{A_q x},\\
 \risk_{L_P}(\delta)&\ge\frac{|b|P_0}{4A_q x},\\
 \risk_{L_Q}(\delta)&\ge\frac{|b|Q_0}{4A_q x}.
 \end{aligned}
\end{equation}
These bounds hold at every sufficiently small noise radius, not only
along a sequence. In the interval model with $B/s>\varphi$, for example,
$P_0=\sqrt{sB/\varphi}$, $Q_0=\varphi P_0$ are strictly interior
and yield a positive common-scale segment. The lower pair has the
same ratio in both worlds, so supplies no relative ratio lower bound.

For arbitrary nonempty $\mathcal G$, a scale segment need not exist.
Choose any one fixed feasible pair $(P_0,Q_0)$, hold its shifts
unchanged, and choose a fixed
$0<b\le\tfrac12\min(1-c,C-1,KP_0/(2\pi))$. With the same $w$,
take instead the strict calibrated harmonic
\begin{align}
 F_A(t)&=t,&
 F_B(t)&=t+\frac{bP_0}{2\pi q^2}(1-\cos wt),\notag\\
 F_B'(t)&=1+(b/q)\sin wt,&
 F_B''(t)&=(2\pi b/P_0)\cos wt .
 \label{eq:unk-fixed-pair}
\end{align}
Both clocks are globally legal, normalized, and have uniform
derivative separation $b/q$ once a period fits in $J$. The first
true echo still agrees exactly, and the same periodic Lipschitz
bound on cosine followed by inversion gives
\eqref{eq:unk-lower-echo} with the fixed shift $Q_B=Q_0$. In either
construction the exact second-channel residual as a function of
emission has maximum $|b|P_0|\sin(\pi qr)|/(\pi q^2)$ over one
period, attained in $J$ if a period fits. The upper slope $C$ and
$|\sin(\pi qr)|\ge2\distz{qr}$ give an actual echo supremum distance
at least $2|b|P_0\kappa/(\pi C q^3)$. Only the upper timing bound is
needed for the minimax lower, but this confirms the cubic timing
scale of these clocks along the chosen denominators.

Apply the same every-scale selection with $D_0=bP_0/c$ to
\eqref{eq:unk-fixed-pair}, which gives
$\risk_f(\delta)\ge b/(2A_q x)$. The joint maximum risk is at least
the derivative risk. Together with the simultaneous upper bounds
this proves \eqref{eq:unk-joint} for all nonempty compact geometries
in the theorem, including singleton geometry sets. The metric
conversion above applies to both pairs. Equations
\eqref{eq:unk-scaled-lower} prove the separate radius lower bounds
under \eqref{eq:unk-scale}, completing Theorem~\ref{thm:unk-joint}.
The separate two-radius maximum loss is also sharp under that
condition. Without scale slack, e.g. $\mathcal T=\{1,\varphi\}$,
$\mathcal A=\{\varphi\}$, or even $\mathcal T=[1,\varphi]$ with
the same ratio set, only $(1,\varphi)$ is feasible. The two radius
risks then vanish identically, while the joint and derivative risks
are still cubic-root. No necessary characterization of absolute-radius
sharpness for all irregular compacts is inferred.

\subsection{Sharp relative geometry and prior degeneracies}

We prove Theorem~\ref{thm:unk-ratio}. Compactness gives attainment in
\eqref{eq:unk-gap}, including zero for a singleton. Two fits have
ratio difference at most $2L_r\delta$ by \eqref{eq:unk-ratio-drift};
their ratios both belong to $\mathcal A_{\rm feas}$. This gives the
upper inequality in \eqref{eq:unk-gap-bounds} for any compact
$\mathcal T$.

For the interval prior, precisely
$\mathcal A_{\rm feas}=\mathcal A\cap[s/B,B/s]$. For any such $r$ choose
\begin{equation}\label{eq:unk-selection}
 P(r)=s\max(1,1/r),\qquad Q(r)=s\max(1,r).
\end{equation}
Their ratio is $r$ and both shifts belong to $[s,B]$. The reciprocal
map is Lipschitz on the positive bounding interval with constant
$r_{\min}^{-2}$, and taking a maximum with 1 is nonexpansive.
Consequently these selected pairs differ in maximum norm by at most
$G_{\rm lip}|r-r'|$, including pairs on opposite sides of 1.
Using the flat clock in each selected geometry gives actual return
functions $t+P(r),t+Q(r)$. If $|r-r'|\le2\delta/G_{\rm lip}$ their
mean datum is feasible for both geometries. Half their ratio
difference is a lower risk, and maximizing over these pairs gives
the left side of \eqref{eq:unk-gap-bounds}.

If for every sufficiently small $h>0$ the feasible gaps include one
in $[kh,h]$, then \eqref{eq:unk-gap-bounds} at $h=2\delta/G_{\rm lip}$
gives a linear lower bound. Conversely if $\risk_r(\delta)\ge a_0\delta$
for all sufficiently small $\delta>0$ with $a_0>0$, use the upper
bound at $\delta=h/(2L_r)$ to obtain $\omega(h)\ge a_0h/(2L_r)$.
Attainment gives the requisite gap. This proves the claimed iff.
A singleton ratio has zero risk; if the ratio prior is finite and
has positive minimum separation $d_r$, the ratio risk is zero for
$2L_r\delta<d_r$. Two distinct feasible ratios therefore do not
suffice for a linear lower law. Arbitrarily close pairs in the
interval model give a linear lower along a sequence, not necessarily
at all scales.

For an example of the all-scale condition, let a fixed prior contain
$\varphi$ and the continued fractions sharing its first $n$ digits
(all ones) and replacing the next complete quotient $\varphi$ by
$1+\varphi$ (digit 2 followed by ones). They are uniformly
bounded-type. If $(q_n,q_{n-1})$ is the lower row of the common
prefix's convergent matrix, its determinant has magnitude 1.
Subtracting the two fractional-linear expressions for the ratios
gives absolute gap
\[
 \frac{1}{(q_n\varphi+q_{n-1})
          (q_n(1+\varphi)+q_{n-1})}.
\]
Both factors grow between consecutive prefixes by a factor at most 2,
so the gaps decrease to zero with consecutive ratios at least $1/4$.
If $\varphi$ is interior to $[s/B,B/s]$, the variants eventually
belong to $\mathcal A_{\rm feas}$. This is an allowed illustrative
prior, not an assumption about every compact BA set.

For general compact $\mathcal T$, \eqref{eq:unk-selection} need not
belong to $\mathcal G$. A valid flat-clock bound is instead
\begin{equation}\label{eq:unk-general-gap}
 \risk_r(\delta)\ge\tfrac12
 \max_{\substack{(P,Q),(P',Q')\in\mathcal G\\
             \max(|P-P'|,|Q-Q'|)\le 2\delta}}
 |Q/P-Q'/P'|.
\end{equation}
The maximum is attained on a compact nonempty set. Hence the all-scale
ratio gap condition remains necessary for a linear lower law, and
all-scale admissible geometry gaps with comparably large ratio gaps
suffice; the interval-prior iff is not promoted to arbitrary compacts
without a suitable realization argument.

\subsection{Physical boundary aliases and relation to earlier results}

If rational ratios were permitted, write $P=mT_0$, $Q=nT_0$ with
positive integers $m,n$ and $T_0>0$. In a prior allowing the common
scale variation, choose fixed small $b>0$ and clocks
\[
 F_A(t)=t,\qquad
 F_B(t)=(1+b)t-\frac{bT_0}{2\pi}\sin(2\pi t/T_0).
\]
They obey both normalizations, $F_B'\in[1,1+2b]$,
$|F_B''|\le2\pi b/T_0$, so small $b$ satisfies the strict prior.
Scale each $B$-world shift by $1+b$ relative to its $A$-world value.
For either shift the sine cancels over an integer number of periods;
the actual returns agree globally despite different metric
derivatives and absolute radii. The ratio agrees in the alias.
Even with fixed shifts the normalized periodic-cosine perturbation
at period $T_0$ gives an exact metric alias.
This is outside \eqref{eq:unk-ba}. If instead differential calibration
were removed, $F_A(t)=t$, $F_B(t)=\lambda t$ and both shifts multiplied
by $\lambda$ give identical returns even at irrational ratio, for
positive $\lambda\ne1$ sufficiently near one within the slope and
geometry slack. Then $F_B'(0)\ne1$, exhibiting the exact absolute
scale ambiguity outside \eqref{eq:unk-prior}.
For finite $E$, perturbations supported outside all used emission
and return intervals can also preserve the maps while changing $F$
elsewhere. Neither global clock rigidity nor a general spacetime
inverse statement follows.

The known-length comparator in \eqref{eq:approx} has zero offset
at exact equality. Here an unequal-shift integral has an unknown
constant, removed by comparison of two calibrated chords.
The fixed-shift harmonic already captures the known-radius metric
mechanism; the scaled affine-minus-sine clock
\eqref{eq:unk-scaled-pair} additionally produces physical radius
separation without removing calibration. The ratio has a distinct
interpretation: for each exact entire-line clock, quotient by the
action of the $P$-return to get a circle in conformal coordinate
modulo $P$; the commuting $Q$-return then has lift translation
number $Q/P$. The classical circle-conjugacy and rotation-number
framework includes Herman's work~\cite{herman}. The estimate
\eqref{eq:unk-ratio-drift} is a finite-aperture comparison of
exact physical maps, not an application of a general Lipschitz
rotation-number theorem to arbitrary noisy circle maps. The
radar construction itself is classical~\cite{perlick}; no priority
for the arithmetic or rotation-number ingredients is asserted.
The contribution here is the calibrated, nonlinear, joint
deterministic absolute-scale modulus and the distinct relative
geometry modulus. These complete-function results establish no
unknown-radius finite-menu or feedback resource law, and do not
extend the experimental scaling of the known fixed golden-pair
theorems.

\section{Exact adaptive recovery with unknown reflectors}
\label{sec:adaptive-unknown-reflectors}

We now count individual actual returns rather than observe complete
return functions. We retain the entire-line clock, unknown geometry and
enlarged common aperture of Section~\ref{sec:unknown-reflectors}.
Neither shift is supplied to the policy. The key is to calibrate every
short chart chord by a prefix of one physical reference orbit at zero,
then replay its discovered signed word at finitely many fixed anchors.
This is not an evaluation of the complete-function comparator at a
sequence of targets, nor a prior estimation of the two numerical shifts.

\subsection{Frozen physical experiment and hard-count risks}

With the metric \eqref{eq:metric} and light speed one, assume exactly
\begin{equation}\label{eq:au-prior}
 \begin{gathered}
 F\in C^2(\R),\quad F(0)=0,\quad F'(0)=1,\quad
 0<c<1<C,\quad c\le F'\le C,\quad |F''|\le K,\quad K>0,\\
 0<s\le B<\infty,\qquad
 \mathcal G=\{(P,Q)\in\mathcal T^2:Q/P\in\mathcal A\}\ne\varnothing,\\
 \mathcal T\subset[s,B]\ \text{compact},\qquad
 \mathcal A\subset(0,\infty)\ \text{compact},\quad
 \varphi\in\mathcal A,\\
 \distz{qr}\ge\kappa/q\quad(q\in\mathbb N,\ r\in\mathcal A),
 \qquad 0<\kappa\le1/2 .
 \end{gathered}
\end{equation}
The feasible ratios need not include $\varphi$; the two shifts are
labeled but need not be ordered. Neither connectedness, a common-scale
segment, nor an all-scale ratio-gap condition is imposed on the prior.
In particular the interval shift prior is a special case. The
stationary, immediate, unobstructed passive reflections and common
spatial convention are exactly those of \eqref{eq:unk-echo}. A label
$S=P,Q$ supplies an actual forward proper-time return
\[
 R_S(t)=F^{-1}(F(t)+S),\qquad S/C\le R_S(t)-t\le S/c.
\]
The radii $L_P=P/2$, $L_Q=Q/2$ are also the proper spatial distances at
calibrated zero, since $a(0)=1$; they are not instantaneous radar
distances. As before $F$ is onto $\R$, and no half-trip reflection clock
is measured.

Fix $J=[u,v]$, $u\le0\le v$, $\ell=v-u>0$, and set
\begin{equation}\label{eq:au-aperture}
 V=\max(v,B/c),\quad J_*=[u,V],\quad E=[e_-,e_+]\supset
 [u-B/c-r_0,V+B/c+r_0],\qquad r_0>0 .
\end{equation}
All these intervals and constants are fixed independently of the clock,
geometry and budget. Only emissions in $E$ are allowed; returns outside
$E$ are legal but supply no new emission aperture.

A deterministic policy selects a label and a physical emission
coordinate in $E$ as a function of the prior and its previous exact
observations, or stops. The same fixed clock and reflectors are used
throughout. Every actual forward observation costs one, including
preparatory and redundant readings. The hard cap is $n$ individual
returns on every admissible history, not an average. Exact-real
computation on measured numbers is uncharged. Neither $F$, $F'$,
conformal coordinates, reflection times, inverse-return queries nor
the unknown numerical shifts are available to the policy. This is
reproducible controlled access as in Section~\ref{sec:adaptive-echo}:
a later query may request an earlier physical emission coordinate.
It is not a single irreversible chronological history.

For target $T$ of the model $\mathcal M=(F,P,Q)$, write
$\risk_T^{\rm ad}(n)$ for the infimum over these policies and their
deterministic estimators of
$\sup_{\mathcal M}d_T(\widehat T,T(\mathcal M))$, the supremum over
\eqref{eq:au-prior}. Use uniform norm on $J$ for $f=F'|_J$, absolute
loss for each radius, and the maximum for the joint target:
\begin{equation}\label{eq:au-loss}
 d_{\rm joint}=
 \max\{\norm{\widehat f-F'}{J},|\widehat L_P-P/2|,
                         |\widehat L_Q-Q/2|\}.
\end{equation}
Use fixed units throughout. Estimator outputs need not themselves
be admissible clocks or geometry pairs.

\begin{theorem}[Unknown-reflector exact adaptive count]
\label{thm:adaptive-unknown-reflectors}
For every fixed prior and aperture \eqref{eq:au-prior}--\eqref{eq:au-aperture},
there are positive constants $a_0,A_0$ and an integer $n_0$,
depending only on that prior and the intervals, such that for every
integer $n\ge n_0$,
\begin{equation}\label{eq:au-main}
 \frac{a_0}{n}\le \risk_f^{\rm ad}(n)
 \le \risk_{\rm joint}^{\rm ad}(n)\le \frac{A_0}{n}.
\end{equation}
In particular the derivative and joint risks are both $\Theta(n^{-1})$.
Each individual absolute-radius risk and their two-radius maximum
risk have simultaneous $O(n^{-1})$ upper bounds. No universal matching
radius-only lower bound is asserted. The sharp local metric orders
hold also for $a$ and $a^2$, alone and jointly with the radii.
The upper bound uses only actual forward queries.
\end{theorem}

We give explicit sufficient constants. A direct $O(N^{-1})$ estimation
of each shift followed by subtraction of two signed sums of length
$O(N)$ could leave an $O(1)$ error in a numerator of size $O(N^{-1})$.
Instead, the construction below calibrates short numerators themselves
to accuracy $O(N^{-2})$ without computing any ideal shift sums.

\subsection{One shared physical table and one charged forward residual}

The return relations, differentiated twice, give globally and
uniformly for each unknown label $S$
\begin{align*}
 R_S'(t)&=\frac{F'(t)}{F'(R_S(t))},\\
 F'(R_S(t))R_S''(t)&=F''(t)-F''(R_S(t))(R_S'(t))^2 .
\end{align*}
Consequently
\[
 \lambda\le R_S'\le\lambda^{-1},\quad |R_S''|\le H,\qquad
 \lambda=c/C,\quad H=(K/c)(1+(C/c)^2).
\]
The charged residual mechanism of Lemma~\ref{lem:echo-inverse}
therefore applies uniformly even though the numerical $Q$ is
unknown. For clarity we reconstruct it here. For integer $N\ge2$,
make $N+1$ actual Q observations at the physical grid
$t_i=e_-+id$, $d=|E|/N$, $0\le i\le N$, denoting $G=R_Q$,
$Y_i=G(t_i)$. The $Y_i$ are strictly increasing; some can lie outside
$E$ in the legal return domain.

For any target $y\in[Y_0,Y_N]$, find its stored bracket
$[l,h]=[t_i,t_{i+1}]$, resolving endpoint ties deterministically.
Set $M=(G(h)-G(l))/d\ge\lambda$ and compute
\[
 x_0=l+(y-G(l))/M,\qquad
 x_1=\Pi_{[l,h]}\left(x_0+\frac{y-G(x_0)}{M}\right),
\]
where $\Pi$ denotes projection and the one value $G(x_0)$ is an
additional charged forward reading. For the proof only, let
$x^*=G^{-1}(y)$. Both $x_0,x^*$ lie in the bracket. The chord
interpolation error at $x$ is bounded by $H(x-l)(h-x)/2\le Hd^2/8$
by the second derivative bound. Hence
$|x_0-x^*|\le Hd^2/(8\lambda)$. If $x_0\ne x^*$, the secant slope
between them and $M$ are both in the range of $G'$ on the same
cell, of diameter at most $Hd$. The unclipped corrected error is
the initial error times one minus their slope ratio. Clipping cannot
increase distance to $x^*$, and the coincident case has zero residual.
Thus
\begin{equation}\label{eq:au-residual}
 |x_1-x^*|\le D_1d^3,\qquad D_1=H^2/(8\lambda^2).
\end{equation}
Both $x_0$ and $x_1$ belong to $E$. Endpoint targets can use a
neighboring cell with a redundant counted reading. The bracket lookup
and clipping are computation only, not calls to a true inverse.

Set
\begin{equation}\label{eq:au-drift-const}
 L=CD_1|E|^3,\qquad \eta=L/N^2 .
\end{equation}
A positive P return adds exactly $P$ in true conformal coordinates.
A nominal negative Q step using \eqref{eq:au-residual} adds $-Q$ with
conformal discrepancy at most $CD_1d^3=L/N^3$ by $F'\le C$.
Thus drift adds in the proof-only $F$ coordinate, rather than
multiplying by a physical Lipschitz constant at every step. The same
table will serve every base and every inverse task.

\subsection{Uniform arithmetic on the unknown strip}

For analysis only define ideal nodes
\begin{equation}\label{eq:au-orbit}
 w_0=0,\qquad w_{i+1}=
 \begin{cases}w_i+P,&w_i\le0,\\w_i-Q,&w_i>0.\end{cases}
\end{equation}
They lie in $I=(-Q,P]$: the zero tie goes to $P$, and a subtraction
occurs only from a strictly positive point, so $-Q$ is excluded.
Modulo the circumference $T_0=P+Q\in[2s,2B]$, $w_i\equiv iP$.
The corresponding rotation has step $\alpha=P/T_0$. These numbers
are not supplied to or computed by the policy.

\begin{lemma}[Uniform strip spacing and all-scale mesh]
\label{lem:au-mesh}
Put $A_s=s\kappa$, $\beta=A_s/(2B)$ and $G_0=2B(\beta^{-1}+2)$.
For every $N\ge2$, all distinct first $N$ nodes have real separation
at least $A_s/N$; each nonzero node has absolute value at least
$A_s/N$. All adjacent gaps in increasing linear strip order and both
distances of extreme nodes to the strip endpoints are at most $G_0/N$.
\end{lemma}
\begin{proof}
For any integer $k\ge1$ choose a nearest integer $m'$ to $k\alpha$,
so $0\le m'\le k$. If $m'>0$, with $r=Q/P$,
\[
 T_0\distz{k\alpha}
 =|(k-m')P-m'Q|
 =P|(k-m')-m'r|\ge s\kappa/m'\ge A_s/k .
\]
This includes $m'=k$. For $m'=0$ the left side is $kP\ge s$,
again sufficient. Thus $\distz{k\alpha}\ge\beta/k$, and the
circular spacing, hence the real spacing, of distinct first $N$
nodes is at least $A_s/N$. Comparison with $w_0=0$ gives the
nonzero bound; no later node equals zero.

Pigeonhole the $N+1$ fractional parts of $i\alpha$, $0\le i\le N$,
in $N$ half-open bins. Obtain $1\le q\le N$ and an integer $p$ with
$|q\alpha-p|\le1/N$. Reduce to coprime $p',q'$. The residual only
decreases, so $\beta/q'\le|q'\alpha-p'|\le1/N$, hence $q'\ge\beta N$.
For $0\le i<q'$ the circular distance from $i\alpha$ to $ip'/q'$
is at most $i/(Nq')\le1/N$. The latter residues form an equally
spaced grid, including the case $q'=1$. Every circle point is within
$1/(2q')+1/N$ of a first-$N$ node. The largest circular gap is
therefore at most $1/q'+2/N$, which scales to at most $G_0/N$.
The two distances from the extreme strip nodes to the strip endpoints
sum to the circular seam gap, giving the claimed bounds.
\end{proof}

There is no denominator subsequence, no restriction on the relative
label size, and no reliance on a computed ratio. For large $N$ a
nonzero node adjacent to zero has magnitude at most $G_0/N<s$.
If its index is $k<N$, then $|w_k|\ge A_s/k$ implies
$k\ge A_sN/G_0$. Both step types occur in such a short nonzero
word. This illustrates a near-return at every large integer scale,
rather than postulating an oracle to find formal words.

\subsection{Physical discovery at zero and transported charts}

Choose $N$ large enough, uniformly in the unknown model, that
\begin{equation}\label{eq:au-threshold}
 \eta<cr_0/2,\quad 2\eta\le A_s/(2N),\quad
 G_0/N+\eta<s/2,\quad G_0/N<s .
\end{equation}
For example, it suffices that $N\ge2$ and is strictly greater than
\[
 \max\{\sqrt{2L/(cr_0)},\,4L/A_s,\,4G_0/s,\,\sqrt{4L/s}\}.
\]
For every physical anchor $t_*\in J_*$, \eqref{eq:au-aperture}
and $F'\ge c$ imply that $F(t_*)+[-B,B]$ is contained in
$F(E)$ with spare margin $cr_0$ at each end.

At reference anchor zero start $x_0^0=0$. For $0\le i\le N-2$,
choose an actual P forward step if $x_i^0\le0$, and otherwise the
charged nominal negative Q step of the shared table with target
$x_i^0$. Record each chosen signed label. At $i=0$ the physical and
ideal zero ties agree. Induct simultaneously on the sign decision,
legality and drift. If $|F(x_i^0)-w_i|\le iL/N^3$ for $i>0$,
then the nonzero separation of Lemma~\ref{lem:au-mesh} and
\eqref{eq:au-threshold} imply that $F(x_i^0)$, hence $x_i^0$,
has the sign of $w_i$. The chosen step is therefore the exact
ideal label, not a word computed from estimates of the shifts.

On a positive step the legal emission has a return at the next ideal
conformal coordinate plus current drift, strictly inside $F(E)$
by the margin. Its physical coordinate is in $E$. On a nominal
negative step the proof-only coordinate $F(x_i^0)-Q$ is similarly
inside $F(E)$; its unique physical preimage in $E$ has actual Q
return $x_i^0$. Hence the stored observed table brackets the target.
The one residual emits legally and incurs additional drift at most
$L/N^3$. This closes the simultaneous induction, proving
\[
 x_i^0\in E,\qquad |F(x_i^0)-w_i|\le iL/N^3\le\eta .
\]
In particular no legality premise depends circularly on an unproved
approximation of the orbit.

At any anchor $t_*\in J_*$ now start $x_0=t_*$ and replay the
\emph{same recorded word}, without independently selecting signs.
The same positive-return and negative-preimage margin argument
proves by induction
\begin{equation}\label{eq:au-drift}
 x_i\in E,\qquad
 |F(x_i)-F(t_*)-w_i|\le iL/N^3\le\eta,\quad 0\le i<N .
\end{equation}
Each transition uses exactly one actual forward observation,
including possibly redundant residual readings. No actual backwards
signal or inverse query occurs. The ideal labels are only proof
variables. The reference order $\pi$, obtained by sorting the $x_i^0$,
is the ideal linear order by Lemma~\ref{lem:au-mesh} and $2\eta\le
A_s/(2N)$. All replay charts have this same strict physical order.
No additional measurement is needed to sort or to select a
reference near-return.

\subsection{Exact signed adjacent-prefix identity and calibrated slopes}

Take successive indices $i,j$ in increasing linear order $\pi$.
Let $g=w_j-w_i>0$. By the mesh and threshold,
$A_s/N\le g\le G_0/N<s\le\min(P,Q)$.
In particular both $g$ and $-g$ lie in $I$. If $j>i$, then
$w_{j-i}\equiv g\pmod{T_0}$; the unique representative in $I$
is $g$. If $j<i$, the same argument identifies $w_{i-j}=-g$.
Thus
\begin{equation}\label{eq:au-prefix}
 g=\operatorname{sign}(j-i)w_{|j-i|},\qquad
 1\le |j-i|\le N-1 .
\end{equation}
The identity is exact for either chronological sign. It uses the
small real gap, not just a congruence. The circular seam is excluded:
the chart is a linear interval. For example, at $P=1,Q=\varphi,N=5$
the chronological nodes are $0,1,1-\varphi,2-\varphi,2-2\varphi$.
The last-to-first linear difference is $1-2\varphi$, whereas the
positive circular gap is $2-\varphi$. Such a wrap chord is not used.

For $k=|j-i|$ define the data-computable numerator
$b_{ij}=\operatorname{sign}(j-i)x_k^0$.
The calibration $F(0)=0,F'(0)=1$ implies
$|F(x)-x|\le Kx^2/2$ for both signs by integration.
Also $|x_k^0|\le(|w_k|+\eta)/c=(g+\eta)/c$. Consequently
\begin{equation}\label{eq:au-num}
 |b_{ij}-g|\le\eta+\frac{K}{2c^2}(G_0/N+\eta)^2
 \le U/N^2,\qquad U=L+\frac{K(G_0+L)^2}{2c^2}.
\end{equation}
This is a calibrated short physical prefix, using already available
reference coordinates. The bound is uniform for all adjacent
pairs even if their chronological differences are large. Replay
costs one word per chart rather than one word per chord.

For the corresponding replay nodes $x_i,x_j$, the true conformal
increment differs from $g$ by at most $2\eta$. It follows that
\begin{equation}\label{eq:au-spacing}
 \frac{A_s}{2CN}\le x_j-x_i\le \frac{G_0+2L}{cN}.
\end{equation}
On each physical chord use the piecewise constant estimator
\[
 \widehat f_*(t)=\Pi_{[c,C]}\left(\frac{b_{ij}}{x_j-x_i}\right),
 \qquad x_i\le t\le x_j .
\]
By \eqref{eq:au-num} and \eqref{eq:au-drift}, the numerator error
relative to the true conformal increment is at most $(U+2L)/N^2$.
The true secant averages $F'$, which is $K$-Lipschitz; its difference
from the value at any point in the closed chord is at most
$K(x_j-x_i)$. Projection does not enlarge error to a value of
$F'$ in $[c,C]$. Hence
\begin{equation}\label{eq:au-slope}
 |\widehat f_*(t)-F'(t)|\le D_f/N,\qquad
 D_f=\frac{2C(U+2L)}{A_s}+\frac{K(G_0+2L)}{c}.
\end{equation}
Either incident value is valid at a knot. These are observed
physical secants, not derivatives of the measured return maps.
It is spacing of chart nodes that matters, not spacing of all
actual emission coordinates.

\subsection{Common endpoint coverage, absolute radii and hard count}

Set $\rho=s/(4C)$ and $m=\max(1,\lceil(V-u)/(2\rho)\rceil)$.
Partition $J_*$ into $m$ equal closed physical cells of length
at most $2\rho$ and replay at their midpoints. The conformal
displacement of any assigned point from its midpoint is at most
$C\rho=s/4$. Lemma~\ref{lem:au-mesh} and \eqref{eq:au-drift}
give the chart extremes
\begin{align*}
 F(x_{\min})-F(t_*)&\le -Q+G_0/N+\eta<-s/2,\\
 F(x_{\max})-F(t_*)&\ge P-G_0/N-\eta>s/2 .
\end{align*}
By monotonicity every assigned cell lies inside its chart, including
both fixed endpoints and the cases $u=0$ or $v=0$. Select its
estimate by the fixed partition, resolving common endpoints
deterministically. This gives $\widehat f$ on the whole $J_*$ with
$\norm{\widehat f-F'}{J_*}\le D_f/N$. All anchors depend only on
known constants.

Make two additional actual forward readings at zero
$y_S=R_S(0)$ for $S=P,Q$. They belong to
$[s/C,B/c]\subset J_*$, and $F(y_S)=S$ by calibration. Thus put
\begin{equation}\label{eq:au-radii}
 \widehat L_S=\frac12\int_0^{y_S}\widehat f(t)\,dt,\qquad
 |\widehat L_S-S/2|\le\frac{BD_f}{2cN}.
\end{equation}
The integral is just a finite sum of subcell lengths times the
explicit estimated slopes. It is not an additional measurement.
Covering $J_*$, rather than merely a possibly short $J$, is essential.
The absolute scale comes from the derivative calibration at zero,
not from independent radius data. Both estimates are simultaneous;
one may clip them to $[s/2,B/2]$ without increased loss.

The actual count on admissible histories at this resolution is
\begin{equation}\label{eq:au-count}
 \underbrace{N+1}_{\text{Q table}}+
 \underbrace{N-1}_{\text{reference}}+
 \underbrace{m(N-1)}_{\text{replays}}+
 \underbrace{2}_{\text{radius readings}}
 =(m+2)N+2-m\le(m+2)N+2 .
\end{equation}
Repetitions are counted even if a reading is already available.
For a prescribed hard budget choose $N=\lfloor(n-2)/(m+2)\rfloor$
when $N$ meets the fixed threshold; otherwise give a constant
output with zero queries. On infeasible histories define immediate
termination with bounded output, before any failed bracket,
nonlegal emission or budget overrun. The induction excludes such
failures on legal exact histories. For $n\ge2m+8$ we have
$N\ge n/[2(m+2)]$. Thus for every sufficiently large integer $n$,
\begin{equation}\label{eq:au-upper}
 \risk_{\rm joint}^{\rm ad}(n)
 \le \frac{2(m+2)D_f\max(1,B/(2c))}{n}.
\end{equation}
These are hard individual forward counts, not an average or a
computational complexity estimate. In particular there is no hidden
root-search logarithm or extra per-chord transport.

\subsection{Exact transcript lower at any fixed feasible geometry}

We adapt the transcript mechanism of Section~\ref{sec:adaptive-echo}
without requiring a feasible golden pair. Fix any
$(P_0,Q_0)\in\mathcal G$ and the flat reference $F_0(t)=t$.
Run an arbitrary deterministic hard-cap-$n$ policy against that
model until it stops. There are at most $n$ measured pairs
$(t_i,r_i)$ with labeled shifts $S_i$ and actual returns
$r_i=t_i+S_i$. Cut $J$ at its endpoints, all interior emission
and return endpoints, and the origin when interior. There are at
most $2n+1$ internal cuts, leaving an open gap $(a,b)$ of length at
least $\ell/(2n+2)$. Repeated or clustered queries and early
stopping do not invalidate this count.

Let $t_c=(a+b)/2$, $d_0=(b-a)/4$,
\[
 \xi(z)=\begin{cases}(1-z^2)^3,&|z|<1,\\0,&|z|\ge1,\end{cases}
 \qquad F_1(t)=t+\gamma d_0^2\xi((t-t_c)/d_0),
\]
where the fixed $\gamma>0$ is chosen so that
\[
 \gamma\le\min\{K/12,\ \min(1-c,C-1)/(3\ell)\}.
\]
The support of the perturbation is strictly inside $(a,b)$ and
avoids zero and all measured endpoints. At its boundary
$\xi,\xi',\xi''$ join continuously to zero; inside the support,
$\xi'=-6z(1-z^2)^2$, $\xi''=-6+36z^2-30z^4$. Both derivative norms
are at most $6$ (the second ranges from $-6$ to $24/5$).
Thus $|F_1''|\le K/2$ and
$|F_1'-1|\le6\gamma d_0\le\min(1-c,C-1)/2$. The calibration is
exact, $F_1$ is globally $C^2$, strictly increasing and onto,
and the physical geometry is unchanged.

At each entry $F_1(r_i)-F_1(t_i)=r_i-t_i=S_i$, so by strict
monotonicity the alternative \emph{actual} return is exactly $r_i$.
Inducting from empty history, the deterministic policy chooses
the same coordinates and labels, receives the same observations,
and stops and outputs identically. This is one fixed alternative
constructed using the reference transcript, not a clock changed
during the experiment. Unvisited branches need not be protected.
The lower holds even if the policy knows this fixed geometry.

At $t_c+d_0/2\in J$ the derivative separation is
$27\gamma d_0/16$. Triangle inequality forces at least half the
gap as error in one world for the common output. Since
$d_0\ge\ell/[8(n+1)]$, for $n\ge1$,
\begin{equation}\label{eq:au-lower}
 \risk_{\rm joint}^{\rm ad}(n)\ge \risk_f^{\rm ad}(n)
 \ge\frac{27\gamma\ell}{256(n+1)}
 \ge\frac{27\gamma\ell}{512n}.
\end{equation}
The first inequality follows by projecting joint outputs to their
derivative component. Equations~\eqref{eq:au-upper} and
\eqref{eq:au-lower} prove \eqref{eq:au-main}, with explicit
sufficient constants. For $a$ and $a^2$, the transformations
$x\mapsto1/x$ and $x\mapsto1/x^2$ are bi-Lipschitz on $[c,C]$,
with absolute derivative bounds $[C^{-2},c^{-2}]$ and
$[2C^{-3},2c^{-3}]$. The upper and direct two-world half-separation
lower therefore transfer to each metric target, also jointly with
the radii, completing Theorem~\ref{thm:adaptive-unknown-reflectors}.

The lower fixes the geometry and supplies no radius-only separation.
For example, let $\mathcal T=\{1,1+\sqrt2\}$ and
$\mathcal A=\{\varphi,1+\sqrt2\}$, with bounds containing the
shifts. Both ratios in the prior are badly approximable, with a
common positive constant, but the only feasible pair is
$(1,1+\sqrt2)$. Each radius and the two-radius target have zero
risk for all budgets while the derivative and joint risks retain
order $n^{-1}$. The same issue occurs for any singleton geometry.

\subsection{Relation to earlier experiments and limits}

The known-golden exact feedback theorem
(Theorem~\ref{thm:echo-ad}, introduced in Revision 2) uses known
ideal conformal labels; its noisy extension
\eqref{eq:noisy-main} in Revision 3 is for the same known pair.
The present theorem uses the Revision 4 geometry prior and larger
common aperture of Theorem~\ref{thm:unk-joint}, but replaces complete
labeled functions by charged exact observations. The complete-function
two-base cancellation gives a cubic-root timing modulus, not a
finite-query algorithm. The new observable reference word and
signed-prefix identity supply the all-chord calibration at linear
cost. No unknown-geometry timing-noise rate follows from this
argument, and the older known-geometry noisy or predetermined
results are not promoted to the unknown-geometry experiment.
There is no sharp separate ratio-count or universal radius-only
lower claim.

The arithmetic uses elementary rotation spacing and an all-scale
grid bound; gap and step theory is classical~\cite{slater}, and
circle conjugacy is classical~\cite{herman}. The shared residual
is the earlier charged root-approximation mechanism, not a new
root-finding optimality theorem~\cite{sikorski}. The protected-endpoint
bump extends the familiar optimal-recovery gap idea
\cite{micchelliRivlinWinograd} to actual nonlinear adaptive
returns. The contribution is the exact calibrated physical
finite-query joint resource law in the stated experiment, not
priority for those constituent mathematical techniques.

The original and independent M07 diagnostics reproduce the
forward-query count, orbit order, prefix identities and integration
in selected cases; exact arithmetic is used for the algebraic
strip and transcript tests and floating point for the nonlinear
physical simulations. Those tests are not a proof of uniformity,
an apparatus validation or finite-bit guarantee. No randomized
policy lower bound, unknown-geometry timing noise, single irreversible
chronology, general spacetime reconstruction or curvature result
is asserted. The strict prior and fixed adequate aperture are
substantive; neither the constants nor the aperture are optimized.

\section{Noisy adaptive recovery with unknown reflectors}
\label{sec:noisy-unknown-reflectors}

We combine the wrong-measured-cell residual of
Section~\ref{sec:noisy-feedback} with the observable reference and
signed short prefixes of Section~\ref{sec:adaptive-unknown-reflectors}.
Neither theorem alone provides finite-query recovery with unknown geometry
and adversarial timing errors. We establish the joint count--precision
law for precisely the strict prior and common enlarged aperture of the
latter section, without supplying numerical shift estimates to the policy.
The key is that conformal drift adds even when errors depend on the
entire previous history, and the short prefix is still sufficiently
accurate at the chosen resolution.

\subsection{Frozen experiment and minimax statement}
Retain exactly \eqref{eq:au-prior}--\eqref{eq:au-aperture}, namely
\begin{gather*}
 F\in C^2(\R),\quad F(0)=0,\quad F'(0)=1,\quad
 0<c<1<C,\quad c\le F'\le C,\quad |F''|\le K,\quad K>0,\\
 0<s\le B<\infty,\quad
 \mathcal T\subset[s,B]\text{ compact},\quad
 \mathcal A\subset(0,\infty)\text{ compact},\quad
 \varphi\in\mathcal A,\\
 \mathcal G=\{(P,Q)\in\mathcal T^2:Q/P\in\mathcal A\}\ne\varnothing,
 \qquad \distz{qr}\ge\kappa/q\quad(q\in\mathbb N,\ r\in\mathcal A),
 \qquad 0<\kappa\le1/2.
\end{gather*}
The positive shifts are labeled, not necessarily ordered, and the
feasible ratios need not contain the golden ratio. No connectedness,
common-scale segment or gap condition between distinct feasible ratios
is imposed. The stationary, immediate, unobstructed passive reflections
and calibrated spatial convention are unchanged:
\[
 R_S(t)=F^{-1}(F(t)+S),\quad S=P,Q,\qquad S/C\le R_S(t)-t\le S/c.
\]
The absolute coordinate radii $L_S=S/2$ are also the proper spatial
radii at calibrated zero ($a(0)=1$), not instantaneous radar distances.
The global positive lower slope makes $F$ onto $\R$.
Fix $J=[u,v]$, $u\le0\le v$, $\ell=v-u>0$, and
\[
 V=\max(v,B/c),\qquad J_*=[u,V],\qquad
 E=[e_-,e_+]\supset[u-B/c-r_0,V+B/c+r_0],\quad r_0>0.
\]
All constants and intervals are fixed independently of budget, clock,
geometry and errors. Write $L=|E|$. Only emissions in $E$ are legal;
the entire line is the return domain, not an extra emission aperture.

A deterministic policy knows the prior, aperture, integer budget $n$
and error tolerance $\delta\ge0$, not the actual clock or shifts.
Each controlled exact emission $t\in E$ on one chosen label $S$
produces an actual forward reading
\[
 Y=R_S(t)+\varepsilon,\qquad |\varepsilon|\le\delta .
\]
The true world remains fixed throughout. Errors can depend arbitrarily
on previous queries and observations and the present query, including
different errors at repeated emissions. No distribution, consistency
as a function of emission, or error cancellation is assumed. A noisy
report outside $E$ may be data, not automatically a legal emission.
There is a hard cap of $n$ individual readings on every feasible
history, including preparation and redundant residuals. Exact-real
computation on observations is uncharged. No conformal coordinates,
reflection timestamps, true inverse, derivative or clean return oracle
are available. As in Revision 5, this is reproducible controlled access
and not a single irreversible chronological experiment.

Let $\risk_f^{\mathrm{ad}}(n,\delta)$ and
$\risk_{\rm joint}^{\mathrm{ad}}(n,\delta)$ denote the infima over
such deterministic policies and estimators of the supremum over
admissible worlds and, in each world, over all feasible error
histories, using respectively the uniform derivative loss on $J$ and
the maximum loss \eqref{eq:au-loss}. Estimator outputs need not be
admissible parameter fits. At $\delta=0$ these are the risks of
Section~\ref{sec:adaptive-unknown-reflectors}.

\begin{theorem}[Unknown-reflector deterministic count--precision law]
\label{thm:noisy-unknown-reflectors}
There exist positive constants $a_-,a_+,\delta_0$ and an integer $n_0$
depending only on the fixed prior and aperture, such that simultaneously
for every integer $n\ge n_0$ and every $0\le\delta\le\delta_0$,
\begin{equation}\label{eq:nu-main}
 a_-\max\{n^{-1},\delta^{1/3}\}
 \le \risk_f^{\mathrm{ad}}(n,\delta)
 \le \risk_{\rm joint}^{\mathrm{ad}}(n,\delta)
 \le a_+\max\{n^{-1},\delta^{1/3}\}.
\end{equation}
The upper bound uses only charged actual forward readings. The
individual absolute-radius risks and their maximum have simultaneous
upper bounds of this order; no universal matching radius-only lower
bound is asserted. Constants are uniform over all feasible geometry
pairs and error histories, with no restriction on joint limiting paths.
\end{theorem}

The middle inequality is just projection of the joint output to its
derivative component. We prove the upper bound constructively, then give
two separate lower witnesses, both with fixed feasible geometry.

\subsection{Shared noisy grid and one paid residual}
\label{sec:nu-inverse}

Differentiating the true return relation yields
\[
 R_S'=\frac{F'(t)}{F'(R_S(t))},\qquad
 F'(R_S(t))R_S''=F''(t)-F''(R_S(t))(R_S')^2.
\]
Consequently $\lambda\le R_S'\le\lambda^{-1}$ and
$|R_S''|\le H$, where
\[
 \lambda=c/C,\qquad H=(K/c)(1+(C/c)^2).
\]
The bounds are uniform true-map bounds, not measured derivatives.
For an integer $N\ge2$, put $d=L/N$ and require the known cutoff
\begin{equation}\label{eq:nu-cutoff}
 N^3\delta\le s.
\end{equation}
Charge $N+1$ actual Q readings at $t_i=e_-+id$, writing $G=R_Q$,
$Y_i=G(t_i)+\varepsilon_i$. If $N^2\ge4s/(\lambda L)$ then
$Y_{i+1}-Y_i\ge\lambda d-2\delta\ge\lambda d/2>0$.
The selected measured cell need not contain the true inverse.

Suppose a target $y$ is bracketed by the measured endpoint values
and the proof-only root $x^*=G^{-1}(y)$ belongs to $E$. Select a
measured bracket $Y_i\le y\le Y_{i+1}$ deterministically, using the
last cell at $Y_N$. Compute
\[
 m_{\rm raw}=\frac{Y_{i+1}-Y_i}{d},\quad
 b=t_i+\frac{y-Y_i}{m_{\rm raw}},\quad
 m=\Pi_{[\lambda,\lambda^{-1}]}m_{\rm raw}.
\]
The raw inverse $b$ lies in its physical cell. Charge one actual
forward Q reading at $b$, obtaining $Z=G(b)+\varepsilon_*$, and set
\begin{equation}\label{eq:nu-correction}
 x^+=\Pi_E\bigl(b+(y-Z)/m\bigr).
\end{equation}
There is no additional evaluation at $x^+$, even when the computed
point differs from $b$. The raw slope defines $b$, the clamped slope
is used only for the residual, and projection is onto the full
aperture, not the measured cell.

For completeness let $m_0$ be the true chord slope, which lies in
$[\lambda,\lambda^{-1}]$. Projection gives $|m-m_0|\le2\delta/d$.
The true chord error is at most $Hd^2/8$ by the zero-endpoint quadratic
barriers $\pm H(t-t_i)(t_{i+1}-t)/2$. At $b$ the measured
interpolant equals $y$ and differs from the true interpolant by at
most $\delta$, by convex endpoint weights. Hence
\[
 |G(b)-y|\le Hd^2/8+\delta,\qquad
 |b-x^*|\le h=(Hd^2/8+\delta)/\lambda .
\]
The last bound uses the lower slope on the entire $E$, independent
of true cell membership. Let $D_*$ be the secant slope of $G$
between $b,x^*$, or $G'(b)$ if coincident. Mean-value points for
$D_*,m_0$ are separated by at most $d+h$, so
$|D_*-m|\le H(d+h)+2\delta/d$. The corrected point before projection
minus $x^*$ is exactly
\[
 (b-x^*)(1-D_*/m)-\varepsilon_*/m.
\]
Projection onto $E$ cannot increase its distance to $x^*\in E$.
Thus $|x^+-x^*|\le h[H(d+h)+2\delta/d]/\lambda+\delta/\lambda$.
With $\mu=s/L^3$, define
\[
 A_1=(H/8+\mu L)/\lambda,\qquad
 D_1=A_1[H(1+A_1L)+2\mu L]/\lambda .
\]
By \eqref{eq:nu-cutoff}, $\delta\le\mu d^3$, and $d\le L$
gives $h\le A_1d^2$, $d+h\le(1+A_1L)d$ and
$2\delta/d\le2\mu Ld$. This proves
\begin{equation}\label{eq:nu-residual}
 |x^+-x^*|\le D_1d^3+\delta/\lambda .
\end{equation}
It is the robust residual of Lemma~\ref{lem:noisy-inverse} with
the known cutoff $s$ rather than the unknown numerical shift.
Both premises (measured range and true root in $E$) must be proved
before each inverse task. A biased increasing grid can put $x^*$
outside the measured cell; projection onto that cell would not be
nonexpansive toward $x^*$.

\subsection{Arithmetic of the ideal unknown strip}

For proof only, set $T_0=P+Q$, $I=(-Q,P]$, and
\[
 w_0=0,\qquad
 w_{i+1}=\begin{cases}w_i+P,&w_i\le0,\\ w_i-Q,&w_i>0.\end{cases}
\]
All nodes are in $I$, with the zero tie sent to $P$ and $-Q$
excluded. Modulo $T_0$ we have $w_i\equiv iP$.
Retain the constants of Lemma~\ref{lem:au-mesh},
\[
 A_s=s\kappa,\qquad \beta=A_s/(2B),\qquad
 G_0=2B(\beta^{-1}+2).
\]
Recall the all-scale proof: for $\alpha=P/T_0$ and $k\ge1$ choose
the nearest integer $m'$ to $k\alpha$ ($0\le m'\le k$).
If $m'>0$,
$T_0\distz{k\alpha}=|(k-m')P-m'Q|\ge s\kappa/m'\ge A_s/k$;
if $m'=0$, the value $kP\ge s$ suffices. Therefore
$\distz{k\alpha}\ge\beta/k$. Distinct first $N$ strip labels
have circular and linear separation at least $A_s/N$,
and each nonzero label has absolute magnitude at least $A_s/N$.
By pigeonhole, $1\le q\le N$ and $p\in\Z$ exist with
$|q\alpha-p|\le1/N$. Reducing to coprime $p',q'$ and using the lower
bound yields $\beta N\le q'\le N$. The first $q'$ irrational
residues lie within circular distance $1/N$ of the equally spaced
residues of $ip'/q'$. The largest circular gap is at most
$1/q'+2/N$; after scaling by $T_0\le2B$, every linear adjacent
gap and each extreme-to-strip-end distance is at most $G_0/N$.
This is valid at every integer scale, without any computed ratio or
denominator subsequence. Neither the ideal labels nor the ideal word
are supplied to the controller.

\subsection{Legal reference discovery and replay under arbitrary errors}

Define
\begin{equation}\label{eq:nu-drift-const}
 L_1=CD_1L^3,\quad L_2=C/\lambda,\quad
 \eta_N=L_1/N^2+L_2N\delta,\quad M=L_1+sL_2.
\end{equation}
Then $\eta_N\le M/N^2$. Write $\rho_0=cr_0/(2C)$ and choose
a fixed integer $N_0$ strictly larger than
\[
 \max\left\{2,\sqrt{\frac{4s}{\lambda L}},
 \sqrt{\frac{2M}{cr_0}},\left(\frac{2s}{\lambda\rho_0}\right)^{1/3},
 \frac{4M}{A_s},\frac{4G_0}{s},\sqrt{\frac{4M}{s}}\right\}.
\]
For $N\ge N_0$, this ensures grid order and
\begin{equation}\label{eq:nu-threshold}
 \eta_N<cr_0/2,\quad \delta<\lambda\rho_0/2,\quad
 2\eta_N\le A_s/(2N),\quad G_0/N+\eta_N<s/2.
\end{equation}
For every physical anchor $t_*\in J_*$, its distance to either
edge of $E$ is at least $B/c+r_0$. Thus
$F(t_*)+[-B,B]$ has conformal spare $cr_0$ at both ends of $F(E)$.

At zero start $x_0^0=0$. For $i=0,\ldots,N-2$ choose a P step
if $x_i^0\le0$, setting the next node to its noisy actual return,
and otherwise a nominal negative Q step, setting the next node to
\eqref{eq:nu-correction} with $y=x_i^0$. Record the signed word.
We induct simultaneously on the actual sign choice, legality and
conformal drift. At zero the choice agrees exactly. Suppose $x_i^0$
is legal and $e_i=F(x_i^0)-w_i$ obeys
$|e_i|\le i(L_1/N^3+L_2\delta)$. For $i>0$,
$|w_i|\ge A_s/N$ and $|e_i|\le\eta_N\le A_s/(4N)$:
monotonicity and calibration imply that $x_i^0$ has the sign of $w_i$.
The next signed label is therefore the ideal one.

The notional next coordinate $w_{i+1}+e_i$ has spare at least
$cr_0/2$ within $F(E)$. Its proper preimage is at least $\rho_0$
from each physical edge by $F'\le C$. For a positive step this
preimage is exactly the true P return at $x_i^0$; its noisy report
remains in $E$ since $\delta<\rho_0$, and contributes at most
$C\delta$ additional conformal drift. For a negative step this
preimage is the true inverse $x^*=G^{-1}(x_i^0)$. Its existence
in $E$ was established before inspecting the measured bracket.
By $G'\ge\lambda$,
\[
 y-G(e_-)\ge\lambda\rho_0,\qquad
 G(e_+)-y\ge\lambda\rho_0,\qquad y=x_i^0 .
\]
The measured endpoint errors are less than $\lambda\rho_0/2$,
so $Y_0<y<Y_N$. Both premises of \eqref{eq:nu-residual} hold.
The residual emission $b$ is legal, its report is used as arithmetic
data, and $x^+\in E$. Additional conformal error is at most
$C(D_1d^3+\delta/\lambda)=L_1/N^3+L_2\delta$, by $F'\le C$.
This bounds either step type and completes the induction:
\begin{equation}\label{eq:nu-reference}
 x_i^0\in E,\qquad |F(x_i^0)-w_i|
 \le i(L_1/N^3+L_2\delta)\le\eta_N .
\end{equation}
Drift adds in the proof-only conformal coordinate, with no product
of proper-time Lipschitz factors. The bound allows all errors to
accumulate with the same conformal sign, including adversarial errors
at repeated emissions.

At each fixed anchor $t_*\in J_*$, start $x_0=t_*$ and replay the
same recorded word, without choosing signs afresh. Translate the
notional ideal coordinates by $F(t_*)$; the identical margin argument
on both kinds of step gives
\begin{equation}\label{eq:nu-replay}
 x_i\in E,\qquad |F(x_i)-F(t_*)-w_i|\le\eta_N .
\end{equation}
Histories in different replays need not share any noise values.
Since ideal pair separation is at least $A_s/N$ while pair error is
at most $2\eta_N\le A_s/(2N)$, the observed reference and every
replay have the same strict linear order as the ideal strip.
Sorting $x_i^0$ gives the common permutation $\pi$ with no extra
measurements. This completes the all-history legality, sign and
order proof.

\subsection{Signed short prefixes and the precision cutoff}

For successive indices $i,j$ in increasing linear order $\pi$ let
$g=w_j-w_i>0$. Then
$A_s/N\le g\le G_0/N<\min(P,Q)$ by \eqref{eq:nu-threshold}.
Both signs of $g$ lie in $I=(-Q,P]$. The congruence
$w_j-w_i\equiv(j-i)P\pmod{T_0}$ and uniqueness of the
representative in $I$ show that
\begin{equation}\label{eq:nu-prefix}
 g=\operatorname{sign}(j-i)w_{|j-i|}.
\end{equation}
For $j<i$ the representative is $-g$ before multiplying by the
sign. The circular seam is excluded: the chord uses the small real
linear gap, not its wrap complement. Index $k=|j-i|$ belongs to the
first $N$ reference nodes regardless of how large it is.

The controller computes $b_{ij}=\operatorname{sign}(j-i)x_k^0$.
Calibration at zero gives $|F(x)-x|\le Kx^2/2$ for both signs.
Because $|F(x_k^0)|\le g+\eta_N$, we have
$|x_k^0|\le (g+\eta_N)/c$. Hence
\begin{equation}\label{eq:nu-numerator}
 \begin{split}
 |b_{ij}-g|&\le\eta_N+\frac{K}{2c^2}(G_0/N+\eta_N)^2
 \le U/N^2,\\
 U&=M+K(G_0+M)^2/(2c^2).
 \end{split}
\end{equation}
This is the shared short physical prefix, not the subtraction of
two long weighted sums of estimates of the unknown shifts.
The accumulated numerator error contains $O(N\delta)$ before the
cutoff; division by a chord of scale $1/N$ would give
$O(N^2\delta)$ derivative error. The known cutoff
$N^3\delta\le s$ is what retains the $O(N^{-2})$ numerator
accuracy and the $O(N^{-1})$ derivative accuracy.

For the corresponding replay, the actual conformal increment
differs from $g$ by at most $2\eta_N$. The physical gap obeys
\[
 \frac{A_s}{2CN}\le x_j-x_i\le\frac{G_0+2M}{cN}.
\]
Use on this chord the constant estimate
$\widehat f_*(t)=\Pi_{[c,C]}(b_{ij}/(x_j-x_i))$.
The numerator differs from the true conformal increment by at most
$(U+2M)/N^2$. Also the true secant is an average of $F'$,
whose difference from the derivative at any point on the closed
chord is at most $K(x_j-x_i)$. Projection cannot worsen the error.
Thus
\begin{equation}\label{eq:nu-slope}
 |\widehat f_*(t)-F'(t)|\le D_f/N,\qquad
 D_f=\frac{2C(U+2M)}{A_s}+\frac{K(G_0+2M)}{c}.
\end{equation}
Either incident chord estimate works at a knot. No separate
ratio estimate or per-chord transport is required.

\subsection{All endpoints, noisy radius outputs and hard count}

Set $\rho=s/(4C)$ and $m=\max(1,\lceil(V-u)/(2\rho)\rceil)$.
Partition $J_*$ into $m$ equal closed cells and replay at their fixed
midpoints. Each assigned point differs from its anchor in conformal
coordinate by at most $s/4$. By the extreme-to-end bounds of the
strip and \eqref{eq:nu-replay}, each replay has extremes
\begin{align*}
 F(x_{\min})-F(t_*)&\le -Q+G_0/N+\eta_N<-s/2,\\
 F(x_{\max})-F(t_*)&\ge P-G_0/N-\eta_N>s/2 .
\end{align*}
By monotonicity the closed assigned cell lies inside its chart,
including both endpoints and either one-sided target $J$.
Deterministic choices of partition cell and incident chord yield
a piecewise constant $\widehat f\in[c,C]$ on $J_*$ with
$\norm{\widehat f-F'}{J_*}\le D_f/N$. No extra knot or endpoint
queries are used.

Make two additional actual forward returns at zero, one per label.
The true $y_S=R_S(0)$ belongs to $[s/C,B/c]\subset[0,V]$ and
$F(y_S)=S$. For the noisy report $Y_S$, form
$\widetilde y_S=\Pi_{[0,V]}Y_S$, so $|\widetilde y_S-y_S|\le\delta$
even when the noisy report crosses an endpoint. Estimate
\[
 \widehat L_S=\Pi_{[s/2,B/2]}
 \left(\frac12\int_0^{\widetilde y_S}\widehat f(t)\,dt\right).
\]
Comparing the integral first up to $y_S$ and then across the noisy
endpoint, using $\widehat f\in[c,C]$, proves
\begin{equation}\label{eq:nu-radii}
 |\widehat L_S-S/2|\le\frac{BD_f}{2cN}+\frac{C\delta}{2}
 \le\frac{BD_f/(2c)+Cs/2}{N}.
\end{equation}
The enlargement to $J_*$ is essential when $J$ is too short to
contain the true zero returns. Integration is a finite sum of
physical lengths times observed slopes, not a new measurement.
Let $D_J=\max\{D_f,BD_f/(2c)+Cs/2\}$.

Every full feasible run at resolution $N$ charges exactly
\begin{equation}\label{eq:nu-count}
 \underbrace{N+1}_{\text{Q grid}}+
 \underbrace{N-1}_{\text{reference}}+
 \underbrace{m(N-1)}_{\text{replays}}+
 \underbrace{2}_{\text{radius readings}}
 =(m+2)N+2-m\le(m+2)N+2 .
\end{equation}
Each P step costs one return; each nominal negative Q step costs
one actual Q residual, including repetitions. Computing the corrected
node, sorting, lookup and integration are not physical queries.

For $n,\delta$ choose
\[
 W=\min\{(n-2)/(m+2),(s/\delta)^{1/3}\},\qquad N=\lfloor W\rfloor,
\]
with the second term infinite when $\delta=0$. For $W<2N_0$
use a bounded zero-query estimate. On impossible histories abort
before failed order, range, emission, coverage or budget checks,
with bounded output; the preceding induction excludes such failures
on feasible histories in the claimed regime. It suffices that
$n\ge n_0=\max(4,\lceil2N_0(m+2)+2\rceil)$ and
$\delta\le s/(2N_0)^3$. Then $W\ge2N_0$, $N\ge W/2$,
\eqref{eq:nu-cutoff} holds and the hard count is at most $n$.
Equations~\eqref{eq:nu-slope}--\eqref{eq:nu-radii} give
\begin{equation}\label{eq:nu-upper}
 \risk_{\rm joint}^{\mathrm{ad}}(n,\delta)
 \le 2D_J\max\{(m+2)/(n-2),(\delta/s)^{1/3}\}
 \le a_+\max\{n^{-1},\delta^{1/3}\},
\end{equation}
with $a_+=2D_J\max\{2(m+2),s^{-1/3}\}$. No denominator
subsequence, logarithmic root-search overhead or averaging is needed.

\subsection{Matching lower bounds at any fixed feasible geometry}

Fix an arbitrary $(P_0,Q_0)\in\mathcal G$, even if it is the
only feasible pair or announced to the policy. We give both
mechanisms with the shifts unchanged. None requires golden-ratio
feasibility or common-scale slack.

\paragraph{Count lower.}
Run any deterministic hard-cap-$n$ policy, even one designed for
nonzero $\delta$, on $F_0(t)=t$ with zero errors until it stops.
There are at most $n$ pairs of emission and actual return
$(t_i,t_i+S_i)$ with $S_i=P_0,Q_0$. Cut $J$ at its endpoints,
all observed endpoints interior to $J$ and zero if interior.
At most $2n+1$ internal cuts leave an open gap $(a,b)$ of length
at least $\ell/(2n+2)$. With $t_c=(a+b)/2$, $h=(b-a)/4$,
let
\[
 \xi(z)=\begin{cases}(1-z^2)^3,&|z|<1,\\0,&|z|\ge1,\end{cases}
 \qquad F_1(t)=t+\gamma h^2\xi((t-t_c)/h),
\]
where $\gamma=\min\{K/12,\min(1-c,C-1)/(3\ell)\}>0$.
The support avoids zero and every sampled endpoint, including
those outside $J$. The first two derivatives of $\xi$ inside
the support are $-6z(1-z^2)^2$ and $-6+36z^2-30z^4$, of
absolute magnitude at most $6$; both join continuously to zero.
Hence $|F_1''|\le K/2$ and
$|F_1'-1|\le6\gamma h\le\min(1-c,C-1)/2$. Calibration
and strict global admissibility hold. At each reference entry
$F_1(t_i+S_i)-F_1(t_i)=S_i$; by monotonicity the alternative
actual return is exactly $t_i+S_i$. Induction forces the same
labels, emission coordinates, observations, stopping and estimate,
with zero errors permissible at any declared $\delta$. The
alternative is one fixed clock constructed from the reference
trajectory, not a clock changed during the experiment.
Early stopping and repeated or clustered endpoints cause no problem.

At $t_c+h/2$ the derivative gap is $27\gamma h/16$.
Half separation for the common output implies
\begin{equation}\label{eq:nu-lower-n}
 \risk_f^{\mathrm{ad}}(n,\delta)
 \ge\frac{27\gamma\ell}{256(n+1)}
 \ge \frac{a_n}{n},\qquad a_n=\frac{27\gamma\ell}{512},\quad n\ge1 .
\end{equation}
This is independent of the chosen feasible geometry.

\paragraph{Timing lower at every sufficiently small tolerance.}
For uniform constants over the entire feasible geometry set, take
\[
 b_0=\tfrac12\min\{1-c,C-1,Ks/(2\pi)\}>0,qquad
 F_q(t)=t+\frac{b_0P_0}{2\pi q^2}
             (1-\cos(2\pi qt/P_0)),\qquad q\in\mathbb N.
\]
Its derivative is $1+(b_0/q)\sin(2\pi qt/P_0)$ and second
derivative $(2\pi b_0/P_0)\cos(2\pi qt/P_0)$. The strict global
bounds and both calibrations hold because $P_0\ge s$. Once
$q\ge B/\ell$ a full period fits in $J$ and the uniform
derivative gap from $F_0$ is $b_0/q$.
The true P return is exactly $t+P_0$ in both worlds.
For $r=Q_0/P_0$, reduce the cosine phase increment modulo $2\pi$
and use the cosine Lipschitz bound:
\[
 |F_q(t+Q_0)-F_q(t)-Q_0|
 \le b_0P_0\distz{qr}/q^2.
\]
The global lower derivative bound then proves the actual, nonlinear
Q-echo difference
\begin{equation}\label{eq:nu-echo-lower}
 |R_Q[F_q](t)-(t+Q_0)|\le D_0\distz{qr}/q^2,
 \qquad D_0=b_0P_0/c,\quad t\in\R .
\end{equation}
This is not a first-order timing perturbation.

For each positive $\delta$ put $X=(D_0/(2\delta))^{1/3}$,
$M_q=\lceil X/\kappa\rceil$. It suffices to assume
\[
 \delta\le\frac{b_0s}{2c\max(1,B/\ell)^3},
\]
which gives $X\ge\max(1,B/\ell)$, uniformly in the pair.
Pigeonhole $M_q+1$ fractional parts in $M_q$ bins to find
$1\le q\le M_q$ with $\distz{qr}\le1/M_q$. Uniform BA forces
$q\ge\kappa M_q\ge X$. Since $X\ge1$,
$q\le M_q\le(1+1/\kappa)X$ and $\distz{qr}\le1/q$.
Equation~\eqref{eq:nu-echo-lower} then gives Q-map discrepancy
at most $D_0/q^3\le2\delta$ while the P maps agree.
The selection works at every such tolerance, not merely along
a special sequence.

For each legal emission and label, report the midpoint
\[
 Y_S(t)=\tfrac12\bigl(R_S[F_0](t)+R_S[F_q](t)\bigr).
\]
This report lies within $\delta$ of both actual returns; it need
not itself be a physical return map. In either fixed world the
difference between this report and its actual return is a legal
deterministic error strategy. Every deterministic adaptive policy
therefore receives the same complete transcript, including its
stopping decision, by induction from the empty history. There is
no grant of complete-map access to the upper algorithm: the maps here
only construct a common answer to each individual query.
Half derivative separation and $P_0\le B$ imply
\begin{equation}\label{eq:nu-lower-delta}
 \begin{split}
 \risk_f^{\mathrm{ad}}(n,\delta)&\ge b_0/(2q)
 \ge a_\delta\delta^{1/3},\\
 a_\delta&=\frac{b_0}{2(1+1/\kappa)}
               \left(\frac{2c}{b_0B}\right)^{1/3}.
 \end{split}
\end{equation}
All constants are uniform even over arbitrary choices of the fixed
feasible geometry. At $\delta=0$ the timing lower is trivial.
Take $a_-=\min(a_n,a_\delta)$ and $\delta_0$ the smaller of
the sufficient upper and lower thresholds. The two mechanisms
need not use the same clock pair: the worst-case supremum is at
least each lower separately. This proves Theorem~\ref{thm:noisy-unknown-reflectors}.

\subsection{Scope and relation to the preceding results}

The crossover $\delta$ of order $n^{-3}$ is the same multiplicative
order as for the known golden pair, now with unknown absolute
geometry under the stated compact BA prior and enlarged aperture.
For small target error $\epsilon$, at matching model-dependent
constants, order $\epsilon^{-1}$ actual returns and noise tolerance
of order at most $\epsilon^3$ are necessary and sufficient for the
joint and derivative losses. This is a worst-case information law,
not a hardware cost or precision forecast.

The exact unknown-geometry theorem uses the same reference and
signed-prefix identities, but exact-cell clipping is not stable to
the noisy grid. The new result uses the robust full-aperture residual
and proves legality, additive drift, sign, ordering, calibrated
numerators and the radius integral simultaneously under all histories.
The unknown-geometry complete-function theorem already supplies
fixed-geometry harmonic aliases; here their actual midpoint yields
a legal common adaptive transcript. Classical rotation and
optimal-recovery techniques \cite{slater,micchelliRivlinWinograd},
bounded-noise information theory \cite{kacewiczPlaskota,plaskotaNoisy}
and root approximation \cite{sikorskiWoz} provide context.
No general result about linear or statistical information is used to
claim this nonlinear physical law, and no priority claim is made.

The lower pairs have identical geometry. A singleton feasible
geometry has zero radius-only risk, so no universal sharp separate
radius lower follows. In particular no new ratio-only or
unknown-geometry predetermined-menu result is asserted. The strict
global regularity, known tolerance, exact emission coordinates and
sufficient fixed common aperture are substantive. No randomized
or statistical guarantee, irreversible chronological experiment,
finite-bit implementation, apparatus, general spacetime or curvature
reconstruction claim follows.

The authenticated M08 R01 and independent R02 diagnostics check
charged inverse correction, signed prefix and order, all-history
drift estimates on selected histories, coverage, radius computation,
count and midpoint witnesses. The independent checker additionally
uses exact rational wrong-cell tests on either side of a knot and
raw-versus-clamped slope tests, and a flat-clock example in which
conformal errors accumulate with the same sign. Its nonlinear
simulations include history-dependent errors, swapped labels and
nongolden ratios. Synthetic rational maps test inverse algebra,
not the physical prior; floating-point physical orbits are finite
diagnostics, not a proof of the uniform bound or BA arithmetic.

\section{Mathematical and physical positioning}\label{sec:context}
\paragraph{Local mean-periodic uniqueness.}
The comparator is exactly the unnormalized boxcar integral of $f=g'$:
\begin{equation}
 g(z+S)-g(z)=\int_z^{z+S} f(w)\,dw.
 \label{eq:box}
\end{equation}
If exact two-channel maps coincide for irrationally related $P,Q$, the relevant integrals vanish. In the symmetric case the open interval around $z=F_A(t)$ with half-length $S_*+cr_0/2$ lies in $X$, and its radius exceeds $(P+Q)/2$. Every subinterval of length $P$ or $Q$ starts at a legal point of $X$. In the asymmetric golden case use $(z-Q-cr_0/2,z+P+cr_0/2)$, centered to a ball of radius $(P+Q+cr_0)/2$. Apply Volchkov's local two-radii theorem, Theorem 1(1) of \cite{volchkov}, with radii $P/2,Q/2$ in dimension one. The excluded ratios of positive Bessel zeros of $J_{1/2}$ are exactly the positive rationals. The strict spare aperture and irrational ratio meet the hypotheses; continuity makes the conclusion pointwise. Volchkov credits earlier proofs of the strict-aperture statement including Berenstein, Gay and Yger; see \cite{berensteinGay}. Exact rigidity is thus a direct application of a classical theorem, not a new uniqueness phenomenon.

\paragraph{Multichannel conditioning.}
The finite-interval comparison \eqref{eq:box} is a genuine system of convolution equations. Casey and Walnut \cite{casey} describe strong coprimeness and compactly supported distributional deconvolvers; such an inversion framework need not provide a deterministic uniform timing modulus on the present class. Johnstone and Raimondo \cite{johnstone} study periodic statistical boxcar deconvolution and Diophantine conditioning. De Canditiis and Pensky \cite{deCanditiis}, especially equations (26)--(28) and Theorem 2, improve periodic statistical wavelet reconstruction using several BA channels and simultaneous phase small divisors. Pensky and Sapatinas \cite{penskySapatinas}, equations (2.2) and (5.1), construct BA tuples in prescribed bounded intervals, quantify dimension-dependent constants and analyze growing channel count in statistical sampling. This already establishes the channel-count mechanism and bounded-interval BA construction. Neither their expected squared $L^2$ risks nor their averaging of Fourier-mode noise describes our deterministic sup-norm timing data on a nonperiodic finite physical aperture.

The scaling itself is natural: at integer frequency $q$ relative to $P$, bounded second derivative of the clock allows derivative amplitude of order $q^{-1}$ and primitive amplitude $q^{-2}$; the simultaneous phase error of order $q^{-1/m}$ adds another factor to the echo difference. Balancing gives $m/(2m+1)$. Here the exact nonlinear comparator, bounded legal word and calibrated lower clocks certify that heuristic as matching upper and lower bounds for the physical data at every small noise radius. The prior literature establishes the arithmetic and multichannel framework; no priority claim for the abstract exponent or new general small-divisor theory is warranted. The reviewed sources do not state the full physical theorem with this fixed proper aperture, deterministic timing loss and both endpoint calibrations; that bounded search is not proof of absence of an equivalent result.

For individual queries see the optimal-recovery, sequential-information, root-approximation and irrational-rotation comparisons at the end of Section~\ref{sec:adaptive-echo}, and the deterministic noisy-information comparisons in Section~\ref{sec:noisy-feedback}. The literature on discrete and continuous functional deconvolution is also relevant to sampling; statistical $L^2$ risk and linear information differ from the present deterministic nonlinear forward-query experiments, including their joint count--precision law. The added comparisons do not establish priority or apply the cited general theorems to this nonlinear information family.

\paragraph{Physical scope.}
Proper-time gauge and homogeneity are stipulated, not inferred from an instantaneous radar distance. The fixed-design and known-golden query theorems stipulate known comoving coordinate radii. Section~\ref{sec:unknown-reflectors} instead identifies two unknown stationary coordinate radii (proper radii at calibrated zero) from complete return functions, under its explicit geometry and strict derivative priors. The continuum results use complete return functions; the finite-query results instead count each individual forward return. Sections~\ref{sec:adaptive-echo} and~\ref{sec:noisy-feedback} use the strict prior and fixed golden pair, while Section~\ref{sec:adaptive-unknown-reflectors} uses the strict unknown-geometry prior and enlarged aperture of Section~\ref{sec:unknown-reflectors}, for exact returns only. Section~\ref{sec:noisy-unknown-reflectors} retains that same prior and aperture with arbitrary bounded history-dependent timing errors and proves \eqref{eq:nu-main}. The inherited legal word is a comparison, not extra signaling; the new adaptive policy uses reproducible controlled emissions and actual forward residuals, not backwards signaling or direct inverse queries. For known golden geometry, predetermined bounded additive return-time errors obey \eqref{eq:echo-fixed-noise}; deterministic feedback obeys \eqref{eq:noisy-main} under arbitrary history-dependent bounded return errors, with exact controlled emission coordinates and known tolerance. No sharp multiplicative fixed-menu rate, randomized-menu or randomized-policy lower bound, finite-bit, finite-shot or statistical guarantee is asserted. Reproducible access may require choosing an earlier emission coordinate on a subsequent query, so the theorem is not for a single irreversible chronological experiment. The prior $F\in C^2$ ensures $a\in C^1$, not general classical curvature regularity. There is no curvature, sign, dynamics, field equation, quantum-gravity, general spacetime, unknown-geometry predetermined-menu rate, moving-reflector, detector or apparatus claim. Constants are merely sufficient, the aperture is not optimized, and no apparatus precision forecast is made.

\section{Reproducibility and conclusion}
This revision retains QCSR-M01--M07 and their independent audits, and integrates QCSR-M08 after its independent PASS. All fifteen Rev5 diagnostics are preserved byte for byte and two authenticated M08 diagnostics are added. The reproducibility archive contains seventeen diagnostics, the root and five TeX inclusions, the compiled PDF, README and checksum manifest; the underlying research records are retained separately.

The independent M02 checker tests dimensions 1--5, including 198 exact norm samples, 365 modular collisions, 52 signed words, 528 exact strip edges, and 19,188 physical channel/emission checks using numerical inverse bisection with both one-sided calibrations and strict prior. M03's original checker illustrates a 30-reading alias numerically; its audit has 72 exact separated-tuple rank probes, independent interval sweeps including clustered nodes, exact rational common-component probabilities, numerical true inverse and calibration checks, and 9,999 integer Fibonacci threshold tests. M04's original checker tests the shared grid and one residual per inverse task on twelve nonlinear-clock cases and a 37-query reference history. The independent M04 checker tests 4,178 exact-label rotation nodes, 79,837 budget cases, nine additional nonlinear-clock cases and 41 exact-field reference-transcript cases including zero budget and stopping. The simulators' internal inverse solvers implement the physical forward oracle; their separate truth checks are retrospective only. Numerical residuals, inverse errors and drift checks illustrate, but do not prove, the analytic uniform theorem.

The original M05 diagnostic uses exact arithmetic for a synthetic nonlinear wrong-cell inverse, 2,871 integer-budget cases and 36 identity-clock noisy trajectories. The independent M05 diagnostic records 3,584 wrong-cell bracket cases and 21,504 residual endpoint checks on a synthetic rational map, both clamping directions, 54 nonlinear physical scenarios with eight charts each and 23,720 hard-count cases. The physical oracle uses a true nonlinear forward-return solve internally; truth and drift checks are retrospective. The synthetic maps are not advertised as physical echoes. The diagnostics illustrate the charged correction and hard counts; finite numerical histories do not prove the all-history bounds.

The original M06 diagnostic verified 4,176 signed edges, 1,140 nonlinear comparison edges, 40 two-chord tests, 1,098 physical inverse solves, 999 Fibonacci scale tests, and 84 boundary checks. The independent M06 diagnostic verified 177,268 legal signed edges at 891 integer scales, 292 nonlinear forward edge pairs, 16 calibrated chord tests, 420 high-precision physical echoes, 5,996 all-scale tests, and 41 continued-fraction gap levels. These finite diagnostics supplement the analytic uniform bound.

The original M07 diagnostic passed 16 nonlinear/flat physical cases, including swapped labels and non-golden geometries. The independent M07 checker passed 1,393 strip cases, 139,183 exact quadratic-field short-prefix identities, 1,363 invalid-seam exclusions, 12 additional nonlinear physical simulations and 18 exact rational transcript-algebra tests (the rational surrogate shifts test endpoint algebra only, not the BA prior). Mesh inequalities and physical simulations use floating point; exact arithmetic checks the algebraic identities. Both policies use only a forward callback, and true return equations are solved inside the simulator. The tests are diagnostic, not finite-bit or all-history certificates.

The original M08 checker tests nine chart runs, wrong measured cells and three midpoint tolerances. The independent M08 checker adds exact rational wrong-cell and raw-slope endpoint tests, three chart runs including coherent accumulated drift, protected endpoints, and midpoint tests at three tolerances for each of three nongolden ratios. Both use only charged forward callbacks in the chart policy; finite numerical tests supplement the analytical proof.

In the fixed calibrated homogeneous model, one reflector admits exact aliases, an irrational pair gives exact local rigidity under sufficient aperture, and the specified larger fixed algebraic designs yield successively sharper matched timing-noise exponents with a common aperture. The continuum proof retains the narrower golden aperture and both boundary calibrations. For strict calibration and the golden pair, counting individual exact forward returns gives sharp predetermined power $2/3$ and sharp deterministic adaptive order $n^{-1}$; the exact risk-ratio power is $1/3$. With bounded additive return errors the predetermined bounds \eqref{eq:echo-fixed-noise} remain nonmatching in the count exponent, whereas deterministic feedback has sharp joint multiplicative order $\Theta(\max\{n^{-1},\delta^{1/3}\})$ by \eqref{eq:noisy-main}. This yields a count of order $\epsilon^{-1}$ and timing tolerance of order $\epsilon^3$ for small target uniform error $\epsilon$, at model-dependent matching constants. The exact risk-ratio power is not a uniform noisy risk-ratio theorem. Exact local uniqueness, arithmetic and the constituent numerical techniques are established mathematics; the particular contributions are the certified nonlinear physical timing modulus, finite-query adaptivity separation, robust joint count--precision law, and joint unknown-reflector absolute/relative recovery. For two unknown reflectors in the stated strict uniformly BA model, joint and derivative risks remain cubic-root with complete functions; absolute-radius sharpness separately needs a sufficient feasible scale segment, and relative-ratio linear sharpness in the interval model has an exact prior-gap criterion. For the same unknown-geometry prior and aperture, exact deterministic feedback now has sharp derivative and joint count order $\Theta(n^{-1})$, with simultaneous $O(n^{-1})$ absolute-radius upper risks. Separate radius lower rates need not hold for singleton geometry. With arbitrary bounded return errors, the same unknown-geometry experiment has sharp joint and derivative count--precision order $\Theta(\max\{n^{-1},\delta^{1/3}\})$ by \eqref{eq:nu-main}, with simultaneous radius upper rates and no universal radius-only lower. No unknown-geometry predetermined-menu law or curvature reconstruction is asserted. This manuscript remains separate from QCSR-U.

\paragraph{Declaration.} No apparatus data, external publication or formal submission is asserted.

\section*{AI assistance disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}